\documentclass[12pt,oneside,openany]{report}
\usepackage[paperwidth=6.45in,paperheight=9.5in,margin=.85in,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{15485A}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
pdfauthor={David Ganz},pdftitle={Complete Evaluation Kernels and Prescribed Moduli of Stable Bundles on Surfaces}]{hyperref}
\renewcommand{\chaptermark}[1]{\markboth{Chapter \thechapter}{}}
\makeatletter
\def\@makechapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \large\sffamily\bfseries\color{ink}\@chapapp\space\thechapter\par\nobreak\vskip 6pt
  \interlinepenalty\@M\huge #1\par\nobreak\vskip 20pt}}
\def\@makeschapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \interlinepenalty\@M\sffamily\bfseries\color{ink}\huge #1\par\nobreak\vskip 20pt}}
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.2ex \@plus -1ex \@minus -.2ex}%
  {1.9ex \@plus.2ex}%
  {\normalfont\large\sffamily\bfseries\color{ink}\raggedright\hyphenpenalty=10000}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[chapter]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\OO}{\mathcal O}
\newcommand{\MM}{\mathcal M}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbb C}
\newcommand{\AAf}{\mathbb A}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\GG}{\mathbb G}
\newcommand{\km}{K_m}
\newcommand{\tm}{\mathcal T_m}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Quot}{Quot}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\GL}{GL}

\title{Complete Evaluation Kernels and Prescribed Moduli of Stable Bundles on Surfaces}
\author{David Ganz}
\date{}
\begin{document}
\thispagestyle{empty}
\noindent{\large\sffamily\color{ink}ALGEBRAIC GEOMETRY}\par
\vspace{1.7em}
{\raggedright\huge\sffamily\bfseries\color{ink}
Complete Evaluation Kernels and Prescribed Moduli of Stable Bundles on Surfaces\par}
\vspace{1.4em}
\noindent{\large David Ganz}\par
\vspace{2em}
\noindent\textbf{Abstract}\par\smallskip
\begingroup\small
\noindent
Every complex projective scheme occurs, with its full scheme structure, as an open and closed locus of slope-stable vector bundles in a projective moduli scheme of semistable sheaves on a smooth simply connected complete intersection surface. The surface has ample cotangent bundle and Picard group generated by its hyperplane class. The bundles admit a universal family, have the same integral algebraic K-class and can have arbitrarily negative fixed-determinant expected dimension. We also realize projective morphisms locally in linear systems of surfaces, without assuming flatness.

On a smooth polarized projective variety of dimension at least two in characteristic zero, the kernel of complete evaluation after a high twist takes the Gieseker Harder--Narasimhan filtration of a torsion-free sheaf to its slope counterpart. It detects stability and semistability. We prove a parallel result for pure sheaves of codimension one. Combining these comparisons with a construction by ruling lines, we realize finite lists of Simpson moduli stacks on one surface. For finite-length sheaves a single surface works in every length, also in the relative setting. In the absolute case a fixed source bundle realizes all point Quot schemes as loci of stable pairs.
\par\endgroup
\vfill
\noindent\small\textbf{MSC 2020}\quad 14J60, 14D20, 14F06, 14C05, 14D15
\clearpage
\begingroup\linespread{1.02}\selectfont\tableofcontents\clearpage\endgroup
\chapter{Prescribing a component}\label{ch:intro}

Take the scheme defined on the affine line by $z^q=0$. For $q\ge2$ it has one point and a one-dimensional tangent space. The tangent space gives no indication of $q$. A moduli problem that realizes this scheme must admit a first-order deformation, continue it to a particular order, and obstruct its continuation at the next order. Even that calculation would leave open the possibility of other branches.

The question here is whether we can specify the entire component in advance. We allow the surface and the rank to vary. The answer holds with the same polarization controlling both stability and the projective compactification.

\section{The surface theorem}
If $X$ is polarized, write $\MM_X(P)$ for the stack of pure Gieseker-semistable sheaves with Hilbert polynomial $P$, and $M_X(P)$ for its projective moduli scheme. Unless specified otherwise the base field for moduli constructions is $\CC$. A union of components means an open and closed subscheme with the induced structure sheaf.

\begin{thm}[Prescribed components]\label{th:main}
Let $W$ be a nonempty complex projective scheme. Given $b_0>0$, there are a smooth complete intersection surface $S$ with hyperplane bundle $A$, a polynomial $Q$, and an open and closed immersion
\[
               W\longrightarrow M_S(Q).
\]
The surface is simply connected, $\Omega^1_S$ is ample and $\Pic S=\ZZ[A]$. The image consists entirely of slope-stable vector bundles, admits a universal bundle, and has the following properties.
\begin{enumerate}
\item The fibres have a common rank $r\ge2$, determinant and class in $K^0(S)$. That class is an integral combination of powers of $A$. The second Chern classes agree in the integral Chow group.
\item The complex expected dimension with fixed determinant is less than $-b_0$.
\item If $L$ is a given very ample line bundle on $W$, a universal family can be chosen with class in the subgroup of $K^0(S\times W)$ generated by the $A^i\boxtimes L^j$.
\end{enumerate}
In particular a connected $W$ gives one whole connected component.
\end{thm}

The proof goes through sheaves supported on lines. We give it in Chapters~\ref{ch:ruling}--\ref{ch:num}, using the stability theorem proved first. The assertion on $K^0$ uses perfect complexes and makes sense for singular and nonreduced $W$. A prescribed finite list of connected schemes can be treated as one disjoint union. The invariants are then common to the whole list.

\begin{thm}[Moving surfaces]\label{th:relative}
Let $W\to\AAf^m$ be projective with nonempty fibre over $0$. There are a smooth complete intersection threefold $Z$ with ample cotangent bundle, a linear system of projective dimension $m$ on $Z$, an open neighbourhood $U$ of $0$ in its affine chart and a smooth family $\mathcal S\to U$ of its divisors for which
\[
        W_U\lhook\joinrel\longrightarrow M_{\mathcal S/U}(Q)
\]
is open and closed over $U$. All these objects are slope-stable bundles with a universal family. Their common class on each fibre is given by the same integral polynomial in the hyperplane bundle. The expected dimension can again be required to be less than $-b_0$.
The surfaces are simply connected and have ample cotangent bundle. We may require $\Pic S_0=\ZZ[\OO_{S_0}(1)]$. The Kodaira--Spencer maps of the surfaces are injective on $U$.
\end{thm}

The map $W\to\AAf^m$ need not be flat. The Picard group condition is imposed on the central fibre. The threefold stays fixed as the divisor moves. In Chapter~\ref{ch:move} we give the proof and compute examples of the resulting map of local rings.

\section{The stability theorem}

For an ample line bundle $H$, let $F(m)=F\otimes H^m$. Set
\[
 \km(F)=\ker\big(H^0(X,F(m))\otimes\OO_X\to F(m)\big).
\]
We always use all sections. A slope test only compares subsheaves of strictly smaller positive rank.

\begin{thm}[Filtration comparison]\label{th:kernel}
Let $X$ be smooth, connected and projective of dimension $n\ge2$ over an algebraically closed field of characteristic zero. Fix an ample line bundle $H$. Let $F$ be torsion-free of positive rank or pure of dimension $n-1$. For every sufficiently large integer $m$,
\begin{align*}
 F\text{ is Gieseker-semistable}&\iff \km(F)\text{ is slope-semistable},\\
 F\text{ is Gieseker-stable}&\iff \km(F)\text{ is slope-stable}.
\end{align*}
Applying $\km$ to the Gieseker Harder--Narasimhan filtration gives the slope Harder--Narasimhan filtration. Refinements by Gieseker Jordan--Hölder factors give slope-stable factors in each block. The threshold is uniform on bounded families.
\end{thm}

For support in higher codimension the kernel has slope zero and its slope alone loses information. We prove the corresponding Gieseker statement and a two-step slope test in Chapter~\ref{ch:torsion}. The distinction is essential even for the structure sheaf of a line.

\section{From stable points to categories}

A family of stable points only describes part of a moduli problem. A projective moduli scheme identifies two extensions of the same stable factors when the associated graded objects agree. The stack retains the extension and its automorphisms. Write $\mathcal C_l(W)$ for the stack of coherent sheaves of length $l$.

\begin{thm}[Simultaneous comparison]\label{th:list}
Fix a polarized complex projective scheme $(W,L)$ with $L$ very ample. For a finite list of nonzero Hilbert polynomials $P$ there is one surface as in Theorem~\ref{th:main} and, for each $P$, saturated open and closed immersions
\[
 \MM_W(P)\longrightarrow\MM_S(Q_P),\qquad
 M_W(P)\longrightarrow M_S(Q_P).
\]
All objects in the images are vector bundles. Stability corresponds to slope stability there. Within each common reduced polynomial the choices can be made compatibly with filtrations, morphisms and exact sequences in the specified range.
\end{thm}

\begin{thm}[All lengths]\label{th:points}
On such a surface, chosen for $W$, there is an exact fully faithful functor
\[
 \Psi:\Coh_0(W)\longrightarrow\Coh(S)
\]
from coherent sheaves of finite length. In length $l$ it gives a saturated open and closed immersion
$\mathcal C_l(W)\to\MM_S(lQ)$, with the same property on projective moduli schemes. Its image is a Serre subcategory in the category of semistable sheaves of reduced polynomial that of $Q$. Simple objects go to slope-stable bundles. There are also a single bundle $B$ and a single rational $\delta>0$ for which every $\Quot_W(\OO_W^q,l)$, $q,l\ge1$, is an open and closed subscheme of the projective moduli of $\delta$-semistable pairs from $B^{\oplus q}$ of target polynomial $lQ$. Its pairs are stable.
\end{thm}

A Serre subcategory is closed under subobjects, quotients and extensions in the indicated abelian category. An arbitrary subsheaf of a bundle need have none of these properties. We retain this distinction throughout. Chapters~\ref{ch:points}--\ref{ch:mat} prove the last theorem and give applications to commuting matrices. Proposition~\ref{prop:cy} treats an autoequivalence on a fixed Calabi--Yau threefold. Theorem~\ref{th:relpoints} also realizes the stacks of every length simultaneously for a projective morphism in the moving family of surfaces.

\section{Outline of the argument}

There are three changes of space. First embed $W\times\PP^1$ in a smooth hypersurface $X$ whose equation prevents a sheaf pulled back along the ruling from moving out of that product, even infinitesimally. Next replace the sheaf on $X$ by successive complete evaluation kernels. Recovering the sheaf by dual evaluation makes this step reversible in an open neighbourhood. Finally cut down to a surface. At the last cut the obstruction space can grow. Injectivity of the map out of the old obstruction space suffices for lifting. Properness and control of every extension of the stable factors turn the resulting open immersions into inclusions of whole components.

The numerical difficulty occurs in the middle step. A putative destabilizer produces a generated quotient of uncontrolled rank. Counting its sections on a curve is useful only after removing the contribution of each trivial direction. The second term of the resulting estimate then agrees with Riemann--Roch. An integral degree argument turns that agreement into an exact statement about subsheaves of the original sheaf.

\section{How to read the comparisons}

For the construction of one prescribed stable component it suffices to use the positive-rank argument, the rank-one ideal route in Chapter~\ref{ch:simpson} and the restriction comparison. The case of divisorial sheaves is needed to treat every polynomial on a fixed higher-dimensional variety. The first step for the all-length theorem uses the higher-codimension result.

\begin{center}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.63\linewidth}@{}}
\toprule
Operation & Information needed for the inverse\\
\midrule
Ruling embedding & A relation with no nonzero solution on each ruling, after tensoring with any module.\\[4pt]
Complete kernel & All maps to the structure sheaf, recovered over the parameter scheme.\\[4pt]
Divisor cut & Isomorphisms in degrees zero and one, injectivity in degree two.\\[4pt]
Projective quotient & Every ordering and extension of the same stable factors.\\
\bottomrule
\end{tabular}
\end{center}
Each line has a separate role. The first controls the support of a deformation. The second recovers a presentation. The third lifts deformations from the divisor. The fourth ensures that no other points of a quotient fibre have been discarded.

\chapter{Precedents and conventions}

\section{Which moduli problem?}

A projective scheme can be recovered from moduli of its own points. The purpose of changing the ambient variety is to require smoothness, low dimension and strong positivity, while using the usual moduli of sheaves. Quiver Grassmannians give a different way to prescribe projective varieties \cite{Reineke}. Hille \cite{Hille} treats the relation between representation spaces, Grassmannians and Hilbert schemes. Vakil's Murphy's Law \cite{Vakil} concerns singularity types up to smooth equivalence and includes stable sheaves. Such an equivalence allows extra smooth variables. Here even a single extra formal parameter would change the assertion for $\Spec\CC[z]/(z^q)$.

Coskun, Huizenga and Kopper \cite{CHK} construct rank-two examples with arbitrarily many components on complete intersection surfaces of Picard rank one. Their use of linear spaces in a hypersurface is especially relevant. We let the rank grow and use a hypersurface carrying a full family of disjoint lines. The starting point for these lines is \cite{Ganz}. We repeat the incidence estimates because the property needed here is a split injection on spaces of relations along the rulings. It has consequences for all sheaves pulled back from the base of the rulings.

\section{Syzygies and stability}

On curves, Butler's theorem \cite[Theorem 1.2]{Butler} is a basic source of stability results for kernels of evaluation at large slope. On surfaces, Ein, Lazarsfeld and Mustopa \cite{ELM} treat sufficiently positive line bundles. Basu and Pal \cite{BP} study the higher-rank stable vector bundle case there. See also Misra and Ray \cite{MR} for numerical criteria. Rekuski \cite{Rek} proves an effective result allowing rank-one torsion-free sheaves in higher dimension. The section estimate in the latter work motivates our use of a generated quotient. Rekuski's del Pezzo result \cite{Del} treats Gieseker-stable inputs.

There is an important overlap with Fourier--Mukai theory. If $\Delta\subset X\times X$ is the diagonal, the transform with kernel $I_\Delta$ applied to $F(m)$ is the derived fibre of
\[
 R\Gamma(F(m))\otimes\OO_X\longrightarrow F(m).
\]
For vanishing higher cohomology and surjective evaluation this is precisely $\km(F)$ in degree zero. On a complex projective K3 surface, Yoshioka's results \cite[Proposition 1.5 and Theorem 1.7]{Yos} already supply the passage from stable sheaves of positive-dimensional support to slope-stable kernels for large twists. See the formulation in Budur and Zhang \cite[Theorem 3.4 and proof of Theorem 1.2]{BZ}. For positive rank the component of the first Chern class along the polarization tends to infinity under twisting, with the orthogonal component and Mukai square fixed. For dimension-one support the last Mukai coordinate tends to infinity. These are the respective large-parameter regimes of that theorem.

Recent results for particular classes of bundles include the Picard-number-one criteria of Jiang and Ren \cite{JR} and Sarkar \cite{Sarkar}, and the Ulrich bundle results of Miró-Roig \cite{Miro} and Mondal \cite{Mondal}. The polarization matters in this question, as the change-of-polarization examples of Misra \cite{Misra} illustrate. We relate the twist, both kinds of stability, and restriction to a single polarization. Our estimates give eventual assertions. No effective threshold uniform in the ambient variety is claimed.

\section{Recovering moduli}

Fantechi and Miró-Roig \cite{FMR} study generalized syzygy bundles built from a vector bundle and a generating subspace. They obtain a locally closed embedding and an open immersion under further hypotheses. Joyce and Song \cite[Corollary 8.5 and proof of Theorem 5.3]{Joyce} use successive twists on a Calabi--Yau threefold to pass from sheaves to bundles on open substacks. These precedents explain two features of our construction. Taking all sections removes the choice of subspace. Controlling the stable factors and lifting their extensions permits comparison on the projective semistable moduli schemes. Our inverse treats torsion inputs and intermediate sheaves that can fail to be locally free.

The output is classical. For example, on $W=\Spec\CC[t]/(t^2)$ the residue field has a free resolution continuing indefinitely with differentials given by $t$. Its positive self-Ext groups have dimension one in every degree. The self-Ext groups of a bundle on a smooth surface vanish above degree two. An identification of classical stacks can therefore coexist with a substantial change of derived morphisms.

\section{Conventions on polynomials and categories}\label{sec:LP}

For a nonzero pure sheaf $E$ of dimension $s$, put
\[
 P_E(z)=\chi(E(z)),\qquad e_E=s!\,[z^s]P_E(z).
\]
Purity means that every nonzero subsheaf has dimension $s$. We compare polynomials at all sufficiently large positive arguments. Gieseker semistability requires $P_D/e_D\le P_E/e_E$ for every nonzero proper subsheaf $D$. Stability requires strict inequality. For positive rank on an integral $n$-fold we also use $p_E=P_E/\rk E$, differing from the multiplicity normalization by the constant $H^n$. Equalities of reduced polynomials are unchanged.

For pure sheaves with one reduced polynomial, semistable objects together with zero form an abelian category of finite length. Indeed the image of a nonzero map between two such objects is at once a quotient and a subsheaf. Its reduced polynomial is squeezed between the two equal values. Any lower-dimensional torsion in the cokernel would enlarge the image to a subsheaf with greater reduced polynomial. The kernel and the nonzero cokernel thus have the same reduced polynomial and are semistable by the inequalities on subobjects or quotients. A strict chain of subobjects has length bounded by multiplicity. We use Harder--Narasimhan filtrations with strictly decreasing reduced polynomials, and Jordan--Hölder filtrations within individual semistable blocks \cite[Chapters 1--3]{HL}.

Here is the uniform section estimate used in all support dimensions. For a fixed Hilbert polynomial and a very ample polarization, take $m$ sufficiently large. If $E$ is pure semistable and $0\ne D\subset E$, then
\begin{align}
 e_E h^0(D(m))&\le e_D P_E(m),\label{eq:LP}\\
 h^0(D(m))P_E(z)&\le P_E(m) P_D(z).\label{eq:LPpoly}
\end{align}
In either line equality holds precisely when the reduced polynomials agree. The first line and its equality case are the numerical assertion used in the proof of Álvarez-Cónsul and King \cite[Theorem 5.1, equation (5.1)]{ACK}, from \cite[Theorem 4.4.1]{HL}. The second is the polynomial form there. A strict leading coefficient inequality gives the second immediately. For equal leading coefficients one needs the equality case of the first. This is why taking the leading term of the second alone would be insufficient.

The subsheaf $D$ may depend on $m$. Serre vanishing on a fixed $D$ would give no such uniformity. In dimension zero the two comparisons reduce to identities. We also use boundedness of pure semistable sheaves with fixed polynomial \cite{Simpson,HL,Langer}, openness of stability in flat families, and the fact that bounded families admit simultaneous regularity bounds. For a fixed finite list of polynomials, every semistable factor of a semistable sheaf in the list has one of finitely many polynomials, by the multiplicity bound.

\chapter{From a destabilizer to a curve}\label{ch:curve}

\section{The quotient that retains all sections}

First take $F$ Gieseker-semistable of positive rank. Comparing the second coefficients of reduced Hilbert polynomials makes $F$ slope-semistable. This weaker conclusion suffices until the equality analysis. We adopt the normalization below for the next three chapters.

Use a very ample power of $H$ and absorb the finitely many residue twists into $F$. Henceforth $H$ is very ample. Write
\[
n=\dim X,\quad h=H^n,\quad \kappa=K_X H^{n-1},
\quad \mu(E)=c_1(E)H^{n-1}/(h\operatorname{rk}E).
\]
Normalize slopes on a complete intersection curve too, dividing ordinary slopes by $h$. Put $r=\operatorname{rk}F$, $x=m+\mu(F)$, $G=F(mH)$, $V=H^0(G)$ and $K=M_G$. For large $m$, evaluation surjects and higher cohomology vanishes. Then $\operatorname{rk} K=\dim V-r$ and $c_1(K)H^{n-1}/h=-rx$.

Suppose $K$ fails slope stability. Take a saturated destabilizing $A\subset K$ of maximal slope and strictly smaller positive rank, using the first filtration term in the unstable case and a same-slope subsheaf in the strictly semistable case. Every subsheaf of $K/A$ has nonpositive slope. Indeed its preimage in $K$ has slope at most $\mu(A)\le0$, since $K$ lies in a trivial bundle. Set
\[
B=(V\otimes\mathcal O_X)/A,\qquad b=c_1(B)H^{n-1}/h.
\]
It is generated and torsion-free, being an extension of $G$ by $K/A$. Every subsheaf of $B$ has slope at most $x$, by intersecting with $K/A$ and mapping to the slope-semistable $G$. Since $H^0(K)=0$, $V$ injects into $H^0(B)$. The destabilizing inequality gives
\[
0\le b<rx,\qquad
h^0(B)-\operatorname{rk}B\ \ge\ \operatorname{rk}A
\ \ge\ b\,\frac{\dim V-r}{rx}. \tag{1}
\]
Here $x>0$ and $b<rx$ follows from $\operatorname{rk}A<\operatorname{rk}K$.

To see both inequalities directly, write $u=\rk A$. The degree of $A$ divided by $h$ is $-b$, so that
\[
 -\frac b u\ \ge\ -\frac{rx}{\dim V-r}.
\]
Also $\rk B=\dim V-u$. The injection on sections follows from $H^0(A)=0$. The bound on $\mu_{\max}(K/A)$ uses the maximal slope of $A$, even if the preimage of the given subsheaf is all of $K$. In the strictly semistable case semistability gives the same bound for every preimage. Generation of $B$ implies $b\ge0$ by taking a determinant.

The main difficulty is that $\rk B$ can grow as fast as $\dim V$. An estimate with bounded error per summand of the restriction of $B$ to a curve would introduce an error of order $m^n$. We shall use a bound that vanishes exactly at slope zero after subtracting rank.

\section{Descent at a gap}

Take a general flag of hyperplanes down to a smooth connected complete intersection curve $C$. Write $t_1\ge\cdots\ge t_q$ for the normalized Harder--Narasimhan slopes of $B|_C$, repeated by rank. General flags give torsion-free restrictions and $C$ misses the nonfree locus of $B$. For example restrict an embedding into a vector bundle using general hyperplanes avoiding the associated points of the cokernel. We have $t_i\ge0$ and $\sum_i t_i=b$ by generation. Whenever $t_j-t_{j+1}>1$, the filtration subbundle of rank $j$ is the restriction of a saturated rank-$j$ subsheaf of $B$. In particular
\[
\sum_{i\le j}t_i\le jx . \tag{2}
\]
This inequality also holds at the final index.

Here is the descent argument, in the spirit of Grauert--Mülich \cite[Chapter 3]{HL}. Use the incidence of points and ordered tuples of $n-1$ hyperplanes containing the point, with projection $p$ to $X$ and projection to the tuple space. Over a dense open of tuples the filtration subbundle exists relatively, by taking the unique filtration on the geometric generic curve, descending by uniqueness in characteristic zero, and spreading out with semistability open. Along a general curve fibre the relative cotangent bundle of $p$ is a direct sum of $n-1$ globally generated bundles of degree $h$. Indeed each incidence factor is a projective bundle of lines in the evaluation kernel of $H$. The chosen hyperplane gives a constant line inside this kernel on $C$. The corresponding relative cotangent restricted to the curve is the dual of the quotient by that line, up to a constant line factor. This dual is globally generated because the quotient embeds as a subbundle in the constant space modulo the same line.

The second fundamental map of the filtration subbundle along $p$ goes from the subbundle to the quotient tensored with that relative cotangent. Each cotangent summand has normalized maximal slope at most one by generation and degree. The gap therefore forces the map to be zero by additivity of maximal slopes of tensor products on curves in characteristic zero. This map is the derivative of the Grassmannian map on the fibres of $p$. Those fibres are products of projective spaces. Zero derivative implies a constant rational map on the general such fibre in characteristic zero, so the generic subspace descends to $X$ (over its function field the fibre is rational). Saturate it in $B$. On a general $C$ the descended subsheaf and quotient are locally free and the restriction agrees generically with the given subbundle, hence agrees everywhere by saturation. This proves (2).

\section{Details of the incidence calculation}

We make explicit why a single unit of normalized slope suffices and why the curve need not be a high-degree restriction. Write $L_H=H^0(X,H)$ and $M=\ker(L_H\otimes\OO_X\to H)$. On the smooth locus of $B$ the incidence space $I$ is the fibre product of $n-1$ copies of the bundle of lines $\PP_X(M)$. Over a general ordered tuple $(s_1,\ldots,s_{n-1})$ its fibre for the other projection is $C$. Put $M_i=M|_C/\langle s_i\rangle$. Then
\[
 \Omega^1_{I/X}|_C =
 \bigoplus_i M_i^\vee\otimes\langle s_i\rangle .
\]
The sequence presenting $M_i$ has the form
\[
 0\to M_i\to (L_H/\langle s_i\rangle)\otimes\OO_C
                   \to H|_C\to0.
\]
In particular $M_i^\vee$ is generated and has ordinary degree $h$. Its Harder--Narasimhan slopes are nonnegative since every quotient bundle is generated. Therefore the greatest normalized slope is at most one, independently of the projective embedding dimension.

Let $D_C$ denote the term of the relative filtration at the gap. On the open where the Grassmannian map is defined, the differential along $p$ is the composite of differentiation in a frame pulled back from $X$ and projection modulo $D_C$. A change of such frame is constant along the fibres. The composite is $\OO$-linear because the extra term in the Leibniz rule takes values in $D_C$. Its restriction to a general curve belongs to
\[
 \Hom\big(D_C,(B|_C/D_C)\otimes\Omega^1_{I/X}|_C\big).
\]
The minimal slope of the source is $t_j$ and the maximal slope of the target is at most $t_{j+1}+1$. Here we use semistability of tensor products on curves in characteristic zero \cite{RR,HL}, followed by the filtrations. Hence this Hom group is zero.

One can see descent at the generic point using a single nonzero Plücker coordinate. Divide by it on its affine chart. Each remaining coordinate belongs to a rational function field over $k(X)$ and has all relative partial derivatives zero. In characteristic zero it belongs to $k(X)$, by considering one variable at a time. The Grassmannian equations descend with the coordinates. Intersect the resulting generic subspace with $B$ to obtain a saturated coherent subsheaf. Both it and its quotient are locally free off codimension at least two. A general curve misses these sets and meets the open of agreement densely. Two saturated subbundles of a bundle on a smooth curve with the same generic subspace coincide. Thus the numerical inequality (2) holds for this actual curve filtration.

Only finitely many filtration terms need to be spread for a given $B$. The geometric generic filtration is defined over a finite extension, and uniqueness makes it invariant under the Galois group of a finite normal extension. Faithfully flat descent and generic flatness give the relative subbundles after shrinking the parameter space. Semistability on the fibres is open and the slopes are then constant. This justifies imposing all the generic conditions simultaneously. No flag is required to work for every possible $B$.

\chapter{Counting sections with a variable rank}\label{ch:count}

\section{The two leading coefficients}

Let $g$ be the genus of $C$, so $2g-2=\kappa+(n-1)h$. A semistable bundle on $C$ of normalized slope $u$ has at most $P(u)$ sections per rank, where
\[
P(u)=
\begin{cases}
0 & u<0,\\
hu+1 & 0\le hu\le 2g-2,\\
hu+1-g & u\ge0,\ hu>2g-2 .
\end{cases}
\]
The middle estimate follows by subtracting points until the slope is negative. The last follows by duality and Riemann--Roch. Define, for $t\ge0$,
\[
S(t)=\sum_{j\ge0}\binom{j+n-2}{n-2}P(t-j)-1.
\]
Then
\[
h^0(B)-\operatorname{rk}B\le\sum_i S(t_i). \tag{3}
\]
Indeed apply the hyperplane restriction exact sequence repeatedly, telescoping over negative twists down to the curve at each successive level. Sufficiently negative twists have no sections by torsion freeness, and $j$ is the sum of $n-1$ nonnegative twist indices. On the curve sum the bounds over the filtration factors.

Put $a=h/n!$ and $d=-\kappa/(2(n-1)!)$. We need
\[
S(t)=a t^n+d t^{n-1}+O((1+t)^{n-2}),\qquad
S(t)\le a t^n+C(t+t^{n-1}). \tag{4}
\]
For $T=\lfloor t\rfloor$ and $\theta=t-T$, replacing $P$ on nonnegative inputs by its Riemann--Roch polynomial costs $O((1+t)^{n-2})$ from boundedly many terms. The resulting sum before subtracting one equals
\[
h\binom{T+n-1}{n}+(h\theta+1-g)\binom{T+n-1}{n-1}.
\]
Expansion cancels $\theta$ in the second coefficient and gives (4). The second bound uses also $S(t)\le ht$ for $0\le t<1$. Importantly, arbitrarily many slopes near zero incur no error proportional to the rank. Finally Riemann--Roch on $X$ gives
\[
L:=\frac{\dim V-r}{rx}=a x^{n-1}+d x^{n-2}+O(x^{n-3}). \tag{5}
\]
Indeed the coefficient of $m^{n-1}$ in $\dim V$ is $(c_1(F)H^{n-1}-r\kappa/2)/(n-1)!$, and the substitution $m=x-\mu(F)$ cancels the first term.

\section{Where the error is spent}

We expand the summation argument since the precision in (4) matters already for surfaces. On a member $Y$ of a general flag let $Y'$ be the next member. For $E=B|_Y$ the exact sequence for $Y'$ gives
\[
 h^0(Y,E(-l))-h^0(Y,E(-l-1))
 \le h^0(Y',E|_{Y'}(-l)).
\]
The restriction is exact because the general linear form is a nonzerodivisor. On every positive-dimensional $Y$, a torsion-free sheaf embeds into a sum of positive twists of $\OO_Y$ by dual generation and the map into its double dual. This gives the vanishing at the negative end of the telescoping sum. Iterating from $l=0$, the total twist $j$ has $\binom{j+n-2}{n-2}$ presentations as an ordered sum of $n-1$ nonnegative integers. On the curve the section count of a filtered bundle is bounded by the sum for its successive quotients.

For a semistable factor of ordinary slope $\alpha\ge0$, subtract $\lfloor\alpha\rfloor+1$ points to make its slope negative. Each point costs at most the rank in sections. If $\alpha>2g-2$, the dual twisted by the canonical line has negative slope. This proves the two nonzero branches of $P$. When $g=0$, the Riemann--Roch branch includes $\alpha=0$ and gives one section per rank at that endpoint.

For the expansion, the two sums to evaluate are
\begin{align*}
 \sum_{j=0}^T\binom{j+n-2}{n-2}&=\binom{T+n-1}{n-1},\\
 \sum_{j=0}^T(T-j)\binom{j+n-2}{n-2}&=\binom{T+n-1}{n}.
\end{align*}
The second follows by summing the first over truncations $0,\ldots,T-1$. The $n$ factors of the last binomial after multiplication by $n!$ run from $T$ to $T+n-1$. In descending powers of $t$ the coefficient of $t^{n-1}$ in their product is $n(n-1)/2-n\theta$. After adding the first sum with its coefficient, the second coefficient in (4) becomes
\[
 \frac{h((n-1)/2-\theta)+h\theta+1-g}{(n-1)!}
     =-\frac{\kappa}{2(n-1)!}.
\]
The replacement of $P$ changes terms only in the fixed interval $0\le h(t-j)\le 2g-2$, of bounded length even as $t$ grows. The separate treatment of $t<1$ avoids summing the constant part of the error over an uncontrolled number of small slopes.

For comparison, Riemann--Roch \cite[Chapter 15]{Fulton} gives, with $x=m+\mu(F)$,
\[
 p_F(m)=a m^n+(na\mu(F)+d)m^{n-1}+O(m^{n-2})
       =a x^n+d x^{n-1}+O(x^{n-2}).
\]
The subtraction of one before division by $x$ is harmless for $n=2$ as well. In that case (5) reads $L=h x/2-\kappa/2+O(1/x)$. Dropping the constant term in this last expression would leave a first-order error after multiplication by $t_i$ near $x$.

\section{A concentration argument}

The slope list has no fixed rank bound, but fewer than $2r$ entries can be at least $x/2$ by (1). Moreover
\[
t_1\le x+2r
\]
for $x$ large. Otherwise follow the initial block until the first gap greater than one or the end. The first $2r$ positions in such a block, if present, would already violate the bound on the number of large entries. Hence the block has length below $2r$ and every member exceeds $x$, contradicting (2).

By (1) and (3) we must have
\[
\sum_i (S(t_i)-Lt_i)\ge0. \tag{6}
\]
For $t_i\le x/2$, (4)--(5) bound the summand above by $-c_1 x^{n-1}t_i$ for a constant $c_1>0$ and all sufficiently large $x$. On $[x/2,x+2r]$ they bound it above by
\[
-c_2 x^{n-1}(x-t_i)_+ + C_2 x^{n-1}
\]
with $c_2>0$. This follows from the leading term $a t_i(t_i^{n-1}-x^{n-1})$ by the mean-value theorem. Thus (6) implies the total of the small slopes is bounded, and every large slope is $x+O(1)$. There is at least one large slope since otherwise (6) forces $b=0$ and (3) contradicts $\operatorname{rk} A>0$.

Let $j$ count the large slopes, $w=\sum_{i>j}t_i$ and $\Delta=jx-\sum_{i\le j}t_i$. The indices up to $j$ give a descended subsheaf $B'\subset B$, since the gap after them exceeds one for large $x$, or the whole sheaf if $j=q$. Thus $\Delta\ge0$. For these boundedly many large entries, expand again, this time retaining the matching second coefficients. Uniformly for bounded $z$,
\[
S(x+z)-L(x+z)=a(n-1)x^{n-1}z+O(x^{n-2}).
\]
Consequently (6) yields
\[
0\le -a(n-1)x^{n-1}\Delta-c_1 x^{n-1}w+O(x^{n-2}).
\]
Both $\Delta$ and $w$ are nonnegative multiples of $1/(hr)$, since degrees of the descended sheaves are integral. For all sufficiently large $x$ both vanish.

Now $\mu(B')=x$. Its kernel in mapping to $G$ has nonpositive slope if nonzero, and its image has slope at most $x$. Since $x>0$ the kernel must vanish.
At this stage we only know that $G$ is slope-semistable. The inequality $b<rx$ gives $0<j<r$. Set $D=B'(-mH)\subset F$ using the injection just obtained. It has $\mu(D)=\mu(F)$.

\section{Uniform constants and rounding}

Here are details of the two uses of (6). On $0\le t\le x/2$ the coefficient of $x^{n-1}t$ contributed by $a t^n$ is at most $a/2^{n-1}$. All terms $O(t+t^{n-1})$ cost $O(1+x^{n-2})t$. The difference from $Lt$ thus has a negative upper bound $-c_1x^{n-1}t$, including equality at $t=0$. On $[x/2,x]$ we use
\[
 x^{n-1}-t^{n-1}\ge (n-1)(x/2)^{n-2}(x-t).
\]
On $[x,x+2r]$ the same difference has absolute value $O(x^{n-2})$. Together these bounds give
\[
 c_1 w+c_2\sum_{i\le j}(x-t_i)_+\le 2r C_2 .
\]
In particular if there is a tail then $t_{j+1}\le w=O(1)$. The second application of (6) uses the uniform Taylor expansion for the bounded deviations. At $t=x+z$ the two terms $d x^{n-1}$ cancel. The coefficient of $x^{n-1}z$ is $na-a$. The tail still contributes at most $-c_1 x^{n-1}w$. Thus $\Delta+w=O(1/x)$ with constants independent of the rank of $B$.

Individual slopes on the curve can have arbitrarily large denominators. After descent it is only the two sums that have to be rounded. Explicitly
\[
 h w=\deg_H(B/B'),\qquad
 hr\Delta=hrjm+j\deg_H F-r\deg_H B'.
\]
Here $\deg_H$ denotes intersection of the first Chern class with $H^{n-1}$. Both displayed quantities are integers. For $x$ large a nonzero nonnegative multiple of $1/(hr)$ cannot satisfy the bound above. This is the sole integrality argument in the concentration step.

\chapter{Equality and filtrations}\label{ch:HN}

\section{The last inequality}

Retain the notation of Chapter~\ref{ch:count}, and put $v=\dim V$. We have produced a saturated $B'\subset B$ isomorphic to $D(m)$ for a subsheaf $D\subset F$ of rank $j$ strictly between zero and $r$. Its normalized degree is $jx$ after twisting, and the quotient has degree zero.

The quotient $B/B'$ is generated, torsion-free and of degree zero. It is trivial. In positive rank choose generically independent generating sections numbering its rank. Their determinant has no zeros by degree zero. They trivialize its reflexive hull in codimension one, hence everywhere by reflexivity. Since the sections already land in the quotient itself, they trivialize it as well.

Apply the Le Potier--Simpson estimate in \cite[Theorem 5.1 and (5.1)]{ACK} to $D\subset F$. It gives
\[
h^0(B')\le jv/r,
\]
with equality only for identical reduced Hilbert polynomials of $D$ and $F$. This estimate holds simultaneously for all such subsheaves, including ones that depend on $m$. We conclude
\[
j(v-r)/r\ \le\ \operatorname{rk}A
\ \le\ h^0(B)-\operatorname{rk}B
\ \le\ h^0(B')-j
\ \le\ j(v-r)/r .
\]
The first inequality is the destabilizing inequality with normalized degree $jx$ of $B$. All inequalities are equalities. In particular $A$ cannot strictly destabilize, proving slope semistability of $K$. When $F$ is Gieseker-stable the equality for $D$ is impossible. This proves the forward implications.

There is a little more information in this argument. We now know $K$ is semistable, so any saturated $A$ of the same slope and smaller positive rank may be used in the proof. The threshold was independent of $A$.

\begin{prop}[Equality subobjects]\label{prop:eq}
For $F$ semistable of positive rank and $m$ sufficiently large, the saturated proper nonzero smaller-rank subsheaves of $\km(F)$ of the same slope are exactly the $\km(D)$ for proper nonzero subsheaves $D$ of the same reduced polynomial as $F$. The correspondence preserves and reflects inclusion.
\end{prop}
\begin{proof}
The inequalities force $h^0(B)=v$ and $h^0(B')=jv/r$. Hence $V\to H^0(B)$ is an isomorphism. The quotient $B/B'$ is trivial and the composition from $V\otimes\OO_X$ is surjective. It is represented by a constant matrix, so its kernel is $U\otimes\OO_X$ for $U=H^0(B')\subset V$. Taking the inverse image of $B'$ gives
\[
 0\to A\to U\otimes\OO_X\to B'\to0 .
\]
The maps to $G$ identify $U$ with the subspace $H^0(D(m))$ inside $V$. Thus $A=\km(D)$ as a subsheaf of $\km(F)$. The equality case of \eqref{eq:LP} has given $p_D=p_F$.

Conversely such a $D$ and the quotient $F/D$ are semistable with the same reduced polynomial. They are bounded in this range. At a common large twist the sequence of sections is exact and all three sheaves are generated. The snake lemma gives a quotient of kernels equal to $\km(F/D)$, which is torsion-free. Both smaller kernels have the same slope as $\km(F)$. To recover $U$ uniquely from $A$, observe that the image of $A$ spans $U$ in the constant vector space $V$. Indeed a linear functional on $U$ annihilating $A$ would factor through $D(m)$, which has no map to $\OO_X$ by slope semistability and positive slope. Thus inclusions of kernels imply inclusions of the minimal constant spaces, and the images of their evaluations recover the nested $D(m)$.
\end{proof}

This statement concerns saturated subsheaves. Decreasing a sheaf in codimension two preserves slope and can create many additional unsaturated subsheaves.

\section{The reverse comparison}

For any proper positive-rank subsheaf $D$ of smaller rank with strictly larger reduced Hilbert polynomial, consider $K_m(D)\subset K_m(F)$. For large $m$ this is a subsheaf of strictly smaller positive rank, since the dimensions of sections grow with leading coefficients proportional to ranks. Write $P_E$ for the Hilbert polynomial and $p_E=P_E/\operatorname{rk} E$ for a positive-rank sheaf. In the range of generation and vanishing,
\[
\mu(K_m(E))=-\frac{m+\mu(E)}{p_E(m)-1}.
\]
If $\mu(D)=\mu(F)$, then $p_D(m)>p_F(m)$ gives strict destabilization. If $\mu(D)>\mu(F)$, put $a=H^n/n!$ and $d=-K_X H^{n-1}/(2(n-1)!)$. Riemann--Roch gives
\[
\frac{p_E(m)-1}{m+\mu(E)}
=a m^{n-1}+\big((n-1)a\mu(E)+d\big)m^{n-2}
 + O(m^{n-3}).
\]
Again $K_m(D)$ strictly destabilizes, since $n\ge2$. The alternative $\mu(D)<\mu(F)$ is excluded by the polynomial comparison. A full-rank proper subsheaf cannot have greater or equal polynomial because its quotient is nonzero torsion. This proves the converse for semistability. For a strictly Gieseker-semistable $F$, take a proper term of a Jordan--Hölder filtration. Equality of the reduced polynomials gives equality of the kernel slopes and rules out slope stability.

The comparison of the two fractions may also be viewed as an ordering of all possible semistable blocks of a fixed sheaf. The sign is worth recording. If $L_E=(p_E(m)-1)/(m+\mu(E))$ then $\mu(\km(E))=-1/L_E$. The function $u\mapsto-1/u$ is increasing on the positive half-line. If the slopes differ, the coefficient containing $(n-1)a$ decides the comparison. If the slopes agree, the first difference of the reduced Hilbert polynomials decides it, even if it is a constant.

\section{A uniform choice of twist}

The destabilizing subsheaves for the converse can be chosen in a bounded family. Over the geometric generic point of each integral parameter component take a Gieseker Harder--Narasimhan filtration and refine its factors by Jordan--Hölder filtrations. The finite data descend to a finite extension of the function field. Spread to a generically finite cover of a dense open, shrinking for flatness, constancy of the finitely many Hilbert polynomials and openness of geometric Gieseker stability of the factors. The resulting families cover a dense open. On each fibre the grouping with equal reduced polynomial gives the semistable factors and their decreasing order gives the Harder--Narasimhan filtration. Continue by Noetherian induction on the complement. Stratify for flatness initially if needed. Thus the first term needed for the converse has bounded regularity and only finitely many polynomials occur. The estimates of the preceding chapters are uniform.

Finally, for semistable $F$ of fixed polynomial, all factors of all Jordan--Hölder filtrations have the same reduced polynomial with bounded ranks. The terms and factors are semistable of finitely many Hilbert polynomials, so they form bounded families by boundedness of Gieseker-semistable sheaves. Take $m$ uniformly large. Exactness on sections follows by vanishing of higher cohomology, hence taking kernels of the surjective evaluations is exact on these filtrations. The transformed stable factors are slope-stable by the forward implication. Their reduced polynomials are identical by
\[
P_{K_m(E)}(z)=P_E(m)P_{\mathcal O_X}(z)-P_E(z+m).
\]
This proves the assertion on filtrations. In particular one obtains Gieseker Jordan--Hölder filtrations upstairs as well.

The boundedness assertion also follows for the semistable blocks of a Gieseker Harder--Narasimhan filtration by the same spreading argument. Pullbacks to a cover are used to choose flags, so there is no assertion of canonical Jordan--Hölder filtrations on the original base. The Harder--Narasimhan filtration itself is canonical on each geometric fibre.

\begin{proof}[Proof of Theorem~\ref{th:kernel} in positive rank]
For each successive quotient in the Harder--Narasimhan filtration and for each partial term, take the common range of generation and vanishing. The sections lift at each step, so the sequence of kernels is a filtration with quotients the kernels of the blocks. Each quotient is slope-semistable by the forward argument. The preceding comparison makes their slopes strictly decreasing. This characterizes the slope Harder--Narasimhan filtration. The assertion for refinements follows from the last paragraph on stable factors. All choices used only finitely many polynomials and bounded sets of sheaves. Finally for an ample $H$ choose $s>0$ with $H^s$ very ample and apply the result to $F(i)$ for $0\le i<s$ with polarization $H^s$. Substitution $z\mapsto sz+i$ preserves order and equality of reduced polynomials, and slopes are rescaled by a common positive factor for a changed polarization. This recovers all integers $m$.
\end{proof}

\section{A surface calculation}

On $\PP^2$ take $F=\OO\oplus I_Z$ for a finite nonempty subscheme of length $l$. Both summands have slope zero. Their reduced polynomials differ by the constant $l$. Write $v=\binom{m+2}2$ and take $m$ in the range of generation and vanishing for both. The two kernel slopes are
\[
 -m/(v-1),\qquad -m/(v-l-1).
\]
For $m$ large the first exceeds the second by $ml/((v-1)(v-l-1))$. A bound that only sees leading slope asymptotics cannot distinguish these terms. The equality analysis is what allows the theorem to work for arbitrary Gieseker-stable inputs, including those that are strictly slope-semistable.

\chapter{Sheaves on smaller supports}\label{ch:torsion}

\section{A divisor and a bounded error}

We return to a very ample $H$. In this section degrees and slopes are ordinary ones, without division by $H^n$. The leading coefficient of the polynomial of a torsion sheaf of dimension $n-1$ is its divisorial degree divided by $(n-1)!$. This follows from the cycle of generic lengths on the divisorial components, or from Riemann--Roch.

Write $\deg E=c_1(E)H^{n-1}$, and let $d=\deg T>0$ be the multiplicity of $T$. Every globally generated torsion-free sheaf $B$ with $0\le\deg B\le d$ satisfies
\[
h^0(B)-\operatorname{rk}B\le C(X,H,d).
\]
This follows from Rekuski \cite[Proposition 3.5]{Rek}. Here is an elementary version. Restrict along a general flag of members of $|H|$ down to a smooth connected curve $C$. The restrictions remain torsion-free and $B$ is locally free along $C$. Telescoping the hyperplane sequences over negative twists gives
\[
h^0(B)\le\sum_{a\ge0}\binom{a+n-2}{n-2} h^0(C,B|_C(-aH)).
\]
On $C$ all ordinary Harder--Narasimhan slopes are nonnegative by generation and their sum with ranks is at most $d$. A semistable factor of slope $t$ has at most $(t+1)$ sections per rank by subtracting points. Thus the term for $a=0$ is at most $\operatorname{rk}B+d$. For $a\ge1$ only slopes $t\ge aH^n$ contribute, with total rank at most $d/(aH^n)$ and at most $d+1$ sections per rank. The sum stops at $a\le d/H^n$, proving the bound.

For instance the proof gives the valid constant
\[
 d+(d+1)\sum_{a=1}^{\lfloor d/H^n\rfloor}
       \binom{a+n-2}{n-2}\frac d{aH^n}.
\]
The absence of a rank factor is the feature used below. The nonnegative degree of a generated torsion-free sheaf comes from its determinant, just as before.

\section{What happens to the torsion}

Suppose $T$ semistable. Put $V=H^0(T(mH))$, $v=\dim V=P_T(m)$ and $K=K_m(T)$ in the range of generation and vanishing. Thus $K$ has rank $v$ and degree $-d$. Take a saturated subsheaf $A\subset K$ of rank $0<a<v$ with slope at least $-d/v$. Write
\[
B=(V\otimes\mathcal O_X)/A,\qquad R=B_{\rm tor},\qquad B_0=B/R.
\]
Then $R$ injects into $T(mH)$, since $K/A$ is torsion-free. Write $d'=\deg R$ and $d''=\deg B_0$. Both are nonnegative, the latter by generation. The slope assumption gives
\[
a\ge (d'+d'')v/d,\qquad d'+d''<d.
\]
Since $V$ injects into $H^0(B)$, the bound of the preceding section and the Le Potier--Simpson inequality \cite[Theorem 5.1 and (5.1)]{ACK} give
\[
a=v-\operatorname{rk} B_0
\le h^0(R)+h^0(B_0)-\operatorname{rk} B_0
\le d'v/d+C(X,H,d).
\]
Here apply \cite{ACK} to $R(-mH)\subset T$, using zero for the trivial subsheaf. Since $v$ tends to infinity, the integer $d''$ must vanish. A generated torsion-free sheaf of degree zero is trivial. Indeed choose generically independent generating sections numbering its rank. Their determinant trivializes the reflexive determinant by degree zero. The sections then trivialize the reflexive hull in codimension one and hence everywhere, and they already lie in the original sheaf.

Consequently the last estimate holds with zero error. Equality follows throughout, in particular $a=d'v/d$ and $R\ne0$. This precludes strict destabilization. Moreover $h^0(R)=d'v/d$ forces equality of reduced polynomials for $R(-mH)$ and $T$ by \cite{ACK}. Since $d'<d$, this is impossible when $T$ is stable. The two forward implications follow.

The torsion subsheaf in this proof is pure of dimension $n-1$ if nonzero, because it injects into $T(m)$. This explains why its degree vanishes only for the zero sheaf. The bound $a\ge(d'+d'')v/d$ follows by taking first Chern classes in the presentation of $B$, even though $B$ can have torsion. When $d''=0$, the same constant-matrix argument as in Proposition~\ref{prop:eq} gives $A=\km(R(-m))$. Here one uses $\Hom(R,\OO_X)=0$ in the last step.

For a destabilizing subsheaf $T'\subset T$ with greater reduced polynomial and multiplicity $e$, take the induced inclusion $K_m(T')\subset K_m(T)$. We have $0<e<d$ because a proper subsheaf of equal multiplicity has smaller polynomial. For large $m$ these kernels have slopes $-e/P_{T'}(m)>-d/P_T(m)$, respectively. Equality of reduced polynomials for a proper term of a Jordan--Hölder filtration gives equality of slopes instead. The choices can be taken in bounded families by spreading filtrations and Noetherian induction as in Chapter~\ref{ch:HN}. Generation, cohomology vanishing and all polynomial comparisons are therefore uniform. This proves the theorem.

For every semistable block $T_i$ the kernel has slope $-e_i/P_{T_i}(m)$, where $e_i$ is its multiplicity. These slopes strictly decrease in the order of the Gieseker Harder--Narasimhan filtration, by eventual polynomial comparison. The sequence of kernels is exact on the filtration for the common range of twists. Its stable refinements have equal slopes within blocks. As before, scaling the polarization and taking the residue twists treats ample $H$. This proves the remaining case of Theorem~\ref{th:kernel}. The use of $n\ge2$ here ensures $P_T(m)\to\infty$.

\section{Higher codimension}

Let $T$ be pure semistable of polynomial $P$ of degree $d\le n-2$ on $X$. For $m$ sufficiently large uniformly in this moduli problem, $T(m)$ is globally generated with no higher cohomology. Set $V=H^0(T(m))$, $v=P(m)$ and $K=K_m(T)$. Then $\operatorname{rk}K=v$ and $c_1(K)=0$, since the quotient of $V\otimes\mathcal O_X$ is supported in codimension at least two.

\begin{lem} $K$ is Gieseker-semistable. If $T$ is stable then $K$ is Gieseker-stable.

\end{lem}
\begin{proof} Test a saturated subsheaf $D\subset K$ of rank $0<u<v$. Its slope is at most zero as it lies in a trivial bundle. A negative slope already gives strict inequality of reduced Hilbert polynomials. At slope zero the generic subspace of $D$ is constant, say $U\subset V$. Indeed the determinant inclusion gives a nonzero map from the reflexive determinant of $D$ to $\bigwedge^u V\otimes\mathcal O_X$, first in codimension one and then everywhere by reflexivity. A nonzero coordinate is a section of the dual determinant, of degree zero against the polarization. Its zero divisor must be empty. Trivializing with that coordinate makes all the Plücker coordinates constant. Saturation in $K$ now gives
\[
D=K\cap (U\otimes\mathcal O_X).
\]
Write $T'(m)$ for the image of $U\otimes\mathcal O_X$ in $T(m)$. Then $T'\ne0$ and $u\le h^0(T'(m))$.

Apply the polynomial form of the Le Potier--Simpson estimate in \'Alvarez-C\'onsul and King \cite[Theorem 5.1(a),(b)]{ACK}. Uniformly for all such $T$ and all nonzero subsheaves $T'\subseteq T$ one has, in eventual polynomial order,
\[
h^0(T'(m))\, P(t)\ \le\ P(m)P_{T'}(t),
\]
with equality exactly when $T'$ and $T$ have the same reduced Hilbert polynomial. This is the polynomial estimate itself. In particular the equality assertion does not follow merely by dropping the lower coefficients of a polynomial inequality.

Translating the variable by $m$ gives
\[
\frac{P_D(t)}u
=P_{\mathcal O_X}(t)-\frac{P_{T'}(t+m)}u
\ \le\ P_{\mathcal O_X}(t)-\frac{P(t+m)}v
=\frac{P_K(t)}v.
\]
Equality requires $u=h^0(T'(m))$ and equality of reduced polynomials for $T'$ and $T$. If $T$ is stable, that forces $T'=T$, hence $u=v$, which is impossible. \end{proof}

The next step has positive-rank input, so Theorem~\ref{th:kernel} applies.

\begin{prop}[Two evaluations]\label{prop:twostep}
For pure sheaves of any fixed dimension at most $n-2$, a sufficiently high first evaluation carries the Gieseker Harder--Narasimhan filtration to the Gieseker Harder--Narasimhan filtration and detects Gieseker stability. A sufficiently high second evaluation then has the slope conclusions of Theorem~\ref{th:kernel}. For a bounded family the first twist can be chosen uniformly, and for each such fixed twist so can the second.
\end{prop}
\begin{proof}
The first kernel has Hilbert polynomial
\[
 (\tm P)(z)=P(m)P_{\OO_X}(z)-P(z+m).
\]
For two blocks with $P_1/e_1>P_2/e_2$ we have $e_1/P_1(m)<e_2/P_2(m)$ for $m$ large. Consequently
\[
 P_{\OO_X}(z)-\frac{P_1(z+m)}{P_1(m)}
 >
 P_{\OO_X}(z)-\frac{P_2(z+m)}{P_2(m)}
\]
by the leading coefficients of the subtracted polynomials. These are the polynomials per rank of the two kernels. Equal reduced polynomials give equality by linearity. Exactness and the preceding lemma identify the filtration and its refinements. In dimension zero there is a single semistable block, with stable factors of length one. The first kernels form a bounded family by evaluation on finitely many flat strata. Now apply Theorem~\ref{th:kernel}.
\end{proof}

\begin{ex}
If $v\ge2$ and $T$ is supported in codimension at least two, take a one-dimensional $U\subset V$. The intersection of $\km(T)$ with $U\otimes\OO_X$ has rank one and degree zero. The ambient kernel also has degree zero. Thus no such kernel is slope-stable, even if $T$ is stable. In the special case $T=k(x)$ one has $v=1$ and the first kernel is $I_x$. The distinction permits a shorter construction for points of smooth varieties.
\end{ex}

\section{The polynomial transformation}

For later use, if a nonzero polynomial $P$ is realized by a sheaf with rank $\rho$ (zero is allowed), the transformed rank is $P(m)-\rho$. Once this is positive the next evaluation can have arbitrarily large rank. Every occurrence of $\tm$ is linear on polynomials, so positive proportionality is preserved. For an exact sequence of sheaves in any of the semistable categories used above, vanishing of $H^1$ of the twisted subobject gives exactness on sections. With all three evaluations surjective the two exact rows have exact kernels. This last argument applies to actual morphisms, including in flat families with the required base change. It will be used repeatedly.

\chapter{Families and open immersions}\label{ch:families}

\section{Local tests on families}

A family over $T$ is a finitely presented sheaf flat over $T$. On a fixed scheme or on a projective family over $U$, we always pull back the ambient space to $T$ over the specified base. We use the algebraicity of the stack of coherent sheaves with proper support and the usual presentation by open loci in Quot schemes \cite{Stacks,Simpson}. Our semistable stacks are of finite type for a fixed polynomial. Statements about the stack of all sheaves can equally be read on the open charts given by a fixed regularity bound. Testing on these charts avoids any finite-type claim for the entire stack.

Three facts about families will enter. We give the arguments to specify which inverse constructions work on nilpotent thickenings.

\begin{lem}[Perfect complexes on the parameter scheme]\label{lem:perfect}
Let $f:Y\to T$ be smooth and projective and $\mathcal E$ a flat family on $Y$. On locally Noetherian charts the complexes
\[
 Rf_*\mathcal E,\qquad
 Rf_*R\mathcal Hom_Y(\mathcal E,\OO_Y)
\]
are perfect, and formation of either commutes with derived pullback. For the second complex the first argument after pullback is the ordinary pulled-back family.
\end{lem}
\begin{proof}
Locally resolve by finite free modules, taking successive kernels. These kernels are flat over $T$ by the exact sequence criterion. On a fibre a sufficiently high kernel is free locally because the local rings of the fibre are regular with bounded dimension. A finitely presented $T$-flat sheaf free on the fibre at a point is locally free there. Indeed lift a basis and apply Nakayama first to the cokernel and then to the kernel, using flatness for the second application. This proves perfection on $Y$. The dual of a finite locally free complex commutes with pullback. Flatness over the base identifies the derived restriction of $\mathcal E$ with its ordinary restriction. Proper perfect pushforward and derived base change for a flat proper morphism now give both assertions \cite[Tag 0A1G]{Stacks}. All statements used below may be pulled from the Noetherian charts to arbitrary test schemes.
\end{proof}

\begin{lem}[Splitting the complex]\label{lem:split}
Suppose a perfect complex $C^\bullet$ has fibre cohomology zero in degrees $-1,1$ at $t$. Then locally about $t$ its degree-zero cohomology is locally free and commutes with arbitrary derived base change in the sense that
\[
 g^*\mathcal H^0(C^\bullet)\simeq\mathcal H^0(Lg^*C^\bullet).
\]
If the fibre cohomology vanishes in all degrees less than $k$, one may instead choose a representative in degrees at least $k$ near $t$.
\end{lem}
\begin{proof}
Take a bounded free representative. Any entry of a differential invertible at $t$ splits off a two-term identity complex after elementary row and column operations on an open neighbourhood. The neighbouring differentials have no component in that summand since successive differentials compose to zero. Upon termination every remaining differential vanishes modulo the maximal ideal at $t$. The ranks of the remaining terms are therefore the dimensions of the fibre cohomology. In the first case degree zero is isolated. In the second case all terms below $k$ have disappeared. Both properties survive tensoring with any algebra on the neighbourhood.
\end{proof}

Finally, if a map between flat families is injective as a map of sheaves on one fibre, it is injective with flat cokernel near that fibre. This is the fibrewise criterion of flatness applied at every point of the fibre, followed by properness to remove the image of the complement \cite{Stacks,HL}. The condition concerns the injection of sheaves on the whole fibre. The map on the vector spaces at individual points of a fibre may have nonzero kernel. An ideal inclusion along its vanishing locus is an example.

\section{An infinitesimal test for openness}

\begin{lem}\label{lem:open}
Let a morphism of algebraic stacks locally of finite type over $\CC$ be fully faithful on families and locally of finite presentation. Suppose that at closed points a lift of the image across each small extension of local Artinian $\CC$-algebras with residue field $\CC$ comes from a lift in the source, compatibly with the given reduction. Then the morphism is an open immersion.
\end{lem}
\begin{proof}
Full faithfulness makes this a monomorphism. After pullback to a scheme atlas it is a monomorphism of algebraic spaces into a scheme. Take étale charts of the source of this base change. Their maps to the scheme have the infinitesimal lifting property at closed points, with uniqueness for lifts fixing the reduction, by formal étaleness of the chart maps and the monomorphism. Filtering Artin quotients by small extensions shows that the maps on completed local rings at those points are isomorphisms. Equivalently the functors on local Artin rings represented by the completions agree. The criterion for étaleness for locally finite type maps with identical residue fields yields étaleness there \cite{Stacks}. Étaleness is open and the charts are locally of finite type over a field. Hence it holds everywhere. An étale monomorphism is an open immersion, which descends from the atlas.
\end{proof}

Relative applications of this criterion take place over $U$. Once a lift in the target is fixed, so is its structural map to $U$. The lifting problem then uses that map, even if it is nonconstant on an infinitesimal thickening. In particular the proof will not silently replace deformations of a moving surface by deformations on the constant surface.

\section{Passing to projective schemes}

The good quotient in the construction of Simpson moduli \cite[Section 1]{Simpson} identifies the closed points with S-equivalence classes. By S-equivalence we mean equality up to isomorphism of the direct sums of the Jordan--Hölder factors, counted with multiplicity. We use the categorical property, the quotient topology and the sheaf of invariant functions. These are also properties of good moduli spaces in characteristic zero \cite{Alper}.

\begin{prop}[Closing an open image]\label{prop:sat}
Suppose $\mathcal U$ has projective good moduli scheme $U_0$ over a base and is identified with an open substack of a semistable sheaf stack having separated good moduli scheme $M$. Suppose the image contains every object S-equivalent to one of its objects. Then it is open and closed and $U_0\to M$ is an open and closed immersion.
\end{prop}
\begin{proof}
Composing the stack map with the map to $M$ gives a morphism from $U_0$ by the categorical property. Its image is closed by properness. The inverse image of this closed set in the target stack has precisely the points of the open substack by saturation. One can check the equality on closed points in finite-type atlases, since a nonempty constructible difference has a closed point. Consequently the open substack is closed topologically. The quotient topology makes its image open as well. Restricting a good quotient to the inverse image of this open gives a good quotient, with the original invariant structure sheaf there. Uniqueness of the categorical quotient identifies this open scheme with $U_0$. We have used a set-theoretic argument to locate the open, and a categorical argument to identify its full scheme structure.
\end{proof}

For a stable family the only automorphisms over a geometric point are scalars. The stable stack is a $\GG_m$-gerbe over the stable space. An actual family giving a section neutralizes this gerbe on the indicated part. The universal family is then defined up to tensor product by the pullback of a line bundle on the parameter scheme. Such tensor products commute with every operation on families below by the projection formula.

\chapter{Inverting complete evaluation}\label{ch:inverse}

\section{An open substack with an explicit inverse}

Let $X$ be a smooth connected projective $n$-fold, $n\ge3$, with $H^1(X,\OO_X)=0$. We also allow a smooth projective family with these fibre properties. For $G=F(m)$ require
\begin{equation}\label{eq:three}
 \begin{aligned}
 &G\text{ generated},\qquad H^i(G)=0\quad(i>0),\\
 &\Ext^i_X(G,\OO_X)=0\quad(0\le i\le2).
 \end{aligned}
\end{equation}
On a fixed $X$ these hold uniformly on bounded families for $m$ large. The second line uses Serre duality in the form
\[
 \Ext^i_X(G,\OO_X)\simeq
 H^{n-i}(X,G\otimes\omega_X)^\vee.
\]
It works for coherent $G$ without local freeness. In dimension two the last group at $i=2$ can be large. This is the reason for performing the evaluation steps before the last cut.

\begin{prop}\label{prop:inverse}
Let $\mathcal U$ be an open substack of a semistable stack of polynomial $P$ on which \eqref{eq:three} holds and the kernels are semistable. The complete kernel map gives an open immersion into the semistable stack of polynomial $\tm P$. It is fully faithful on morphisms of families of sheaves. It preserves exact sequences whenever the three terms satisfy the hypotheses.
\end{prop}
\begin{proof}
Set $V=H^0(G)$, of dimension $v=P(m)$. On families $V$ denotes the section bundle on the base. The first line of \eqref{eq:three} and Lemmas~\ref{lem:perfect} and \ref{lem:split} give its base change property. The evaluation sequence
\[
 0\to K\to V\otimes\OO_X\to G\to0 \tag{E1}
\]
remains exact on every fibre. The kernel is base-flat, and the polynomial follows from this sequence. Applying $\Hom_X(-,\OO_X)$ gives
\[
\operatorname{Hom}(K,\mathcal O_X)=V^\vee,\qquad
\operatorname{Ext}^1(K,\mathcal O_X)=0
\tag{E2}
\]
by \eqref{eq:three} and $H^1(\mathcal O_X)=0$. Thus $G$ is recovered as the cokernel of the canonical map
\[
K\longrightarrow \operatorname{Hom}(K,\mathcal O_X)^\vee\otimes\mathcal O_X.
\tag{E3}
\]
In particular all homomorphisms are recovered functorially. For a map of kernels, naturality of (E3) gives the map on cokernels. Its map of section spaces is the one on the middle terms by completeness in (E1). Conversely the induced map on kernels is the original one.

For each polynomial this gives an \textbf{open immersion of stacks}. Here are details to account for nonreduced families. Over a Noetherian chart of the target stack, relative derived Hom to the structure sheaf followed by proper pushforward is perfect and has derived base change, since $X$ is smooth projective and the family is flat. At any point in our image its degrees $-1$ and $1$ have zero cohomology by (E2). Split off unit entries of the differentials locally in a finite free representative. The remaining terms in degrees $-1$ and $1$ vanish near that point, leaving degree zero locally free and commuting with base change. This supplies (E3) in families, with the relative space of maps on the base. On a neighbourhood it is injective with flat cokernel by the fibrewise criterion for flatness and properness of $X$. After untwisting, purity and semistability of this cokernel are open conditions. Its polynomial is fixed by (E1). Finally the map from the vector bundle dual to the relative Hom into the section bundle of the cokernel is an isomorphism near the given point, being one on that fibre. These open conditions give the inverse on families. The constructions are intrinsic and hence descend from charts, with arbitrary base change. No simplicity assumption has been used.

Impose in addition membership of the recovered object in the given open substack. This is open on the parameter scheme and holds at every original image point. Thus the inverse gives precisely the image near these points.
\end{proof}

In the extension argument below we allow a collection of source substacks, one for each of the relevant polynomials, closed under the indicated extensions. For a single open without this property the inverse still reconstructs the middle term as a sheaf. Its membership in that particular open has to be checked separately.

\section{Why the inverse is unique}

Write $D(K)=\Hom_X(K,\OO_X)^\vee$. The map $K\to D(K)\otimes\OO_X$ is evaluation against every homomorphism to the structure sheaf. Its naturality gives the commutative diagram of short exact rows
\[
\begin{array}{ccccccccc}
0&\to&K&\to&D(K)\otimes\OO_X&\to&G&\to&0\\
&&\downarrow&&\downarrow&&\downarrow\\
0&\to&K'&\to&D(K')\otimes\OO_X&\to&G'&\to&0 .
\end{array}
\]
A map on the left induces the middle map and then the right map. Taking sections of the right map returns the very same middle coefficient map by completeness. Starting with a map on the right, its section map gives the middle map and then a map on the left. Naturality of the identification of dual section spaces with maps to $\OO_X$ proves the other composite is the identity. These operations make no choices of bases.

For an extension of $K_2$ by $K_1$, the exact row on applying $D$ follows from $\Ext^1(K_2,\OO_X)=0$. The vanishing for the middle term follows from vanishing for both ends. A diagram of the three evaluation inclusions then recovers an extension of $G_2$ by $G_1$. Sections of $G_2$ lift since $H^1(G_1)=0$. This proves extension closure whenever the source accepts these extensions. It also shows directly that the Yoneda classes of extensions are preserved and reflected. Tensor product by a line bundle from the base twists all three columns by that line bundle.

\section{Iteration on the original variety}

\begin{thm}\label{th:internal}
On a smooth connected projective variety $X$ as above with a very ample polarization, every $\MM_X(P)$ is isomorphic to a saturated open and closed substack of some $\MM_X(Q)$ consisting of vector bundles. Stability in the source corresponds precisely to slope stability there. The induced map on projective schemes is open and closed. One sequence of operations works for any prescribed finite list of polynomials.
\end{thm}
\begin{proof}
Include the stable factors and partial filtrations of semistable objects of each polynomial in the list. The resulting reduced polynomials and multiplicities range over finite sets. Take a twist large enough for \eqref{eq:three}, Theorem~\ref{th:kernel} and Proposition~\ref{prop:twostep} at the appropriate support dimensions. Stable factors transform to stable factors with proportional polynomials within each block. Their iterated extensions are semistable. After at least one step on positive-rank inputs the stable factors are slope-stable. A nontrivial equal-polynomial filtration has a first nonzero term of equal slope and rules out slope stability.

Start with the full stacks. At each step Proposition~\ref{prop:inverse} gives openness. A sheaf S-equivalent to a transformed object has a filtration whose factors are the transformed original factors, possibly in a different order. Starting at zero, lift the successive extensions by the preceding diagram. The lifted object is S-equivalent to the original and hence lies in the previous saturated substack. This argument only requires intermediate objects built by extensions of these same factors. Their ranks and polynomials are in the chosen bounded ranges at the first step. At later steps one can make the same choices on all semistable objects of the finitely many transformed polynomials and their factors. Proposition~\ref{prop:sat} gives the assertion on moduli schemes at every step.

At a local ring $R$ of $X$, the evaluation is a surjection of a free module onto the twisted stalk. Twisting does not affect projective dimension. The kernel has projective dimension at most $\max(0,\operatorname{pd}_R F-1)$ by dimension shifting, with the free case following by splitting. Regularity of $R$ bounds the initial projective dimension by $n$. After $n$ steps all output sheaves are locally free, also on the products with parameter schemes by the fibrewise criterion. An additional step with large twist allows any prescribed lower bound on the ranks. All properties persist.
\end{proof}

\section{A range of higher Ext groups}

Suppose in addition that $H^i(X,\OO_X)=0$ for $0<i<n$, as on a smooth hypersurface. Use $X=H$ in the following computation and put $G_j=F_j(m)$ and $K_j=\km(F_j)$.

These components preserve more than tangent spaces during successive evaluation steps. For two sheaves $F_1,F_2$ at the same stage, with corresponding kernels $K_1,K_2$, the construction identifies
\[
\operatorname{Ext}^i_H(K_1,K_2)\simeq
\operatorname{Ext}^i_H(F_1,F_2),\qquad 0\le i\le n-2.
\]
Indeed increase each twist to give $\operatorname{Ext}^i_H(G_j,\mathcal O_H)=0$ for $0\le i<n$ by the same duality argument. Since $H^i(\mathcal O_H)=0$ for $0<i<n$, the evaluation sequence gives $\operatorname{Ext}^i(K_1,\mathcal O_H)=0$ for $1\le i\le n-2$. Applying the two long exact Ext sequences yields
\[
\operatorname{Ext}^i(K_1,K_2)
 \simeq\operatorname{Ext}^{i-1}(K_1,G_2)
 \simeq\operatorname{Ext}^i(G_1,G_2)
\]
for $2\le i\le n-2$. In degrees zero and one, both pairs of groups are the kernel and cokernel of the same map
\[
\operatorname{Hom}(H^0(G_1),H^0(G_2))
 \longrightarrow\operatorname{Hom}(K_1,G_2),
\]
by (E2) and the complete evaluation property. Untwisting gives the assertion. The comparison concerns the evaluation steps on $H$.

Here $V_i=H^0(G_i)$. For the degree-one statement, the two descriptions of the cokernel come respectively from applying $\Hom(K_1,-)$ to the second evaluation and $\Hom(-,G_2)$ to the first. The two maps from $\Hom(V_1,V_2)$ agree by composition with the inclusion and the projection. In higher degrees the outer groups that vanish are cohomology of $G_2$ and the stated groups of maps from $K_1$ to $\OO_H$. This accounts for the endpoint $n-2$. General smooth varieties with $H^1(\OO_X)=0$ only require the inverse of Proposition~\ref{prop:inverse}.

\begin{cor}
For a fixed reduced polynomial and a finite multiplicity bound, all stacks of short exact sequences with the three terms in the range compare with the corresponding full parts of the target stacks. The same holds for flags with the indicated subquotients.
\end{cor}
\begin{proof}
All maps descend by full faithfulness. On geometric fibres, kernels and images in the semistable category of one reduced polynomial have filtrations by the allowed factors. The exact functor on those objects is faithful and therefore reflects exactness. Alternatively the inverse diagram above evaluates an extension directly. For base-flat families, fibrewise injectivity of the first arrow gives a flat cokernel. The induced map of that cokernel to the last term is an isomorphism on fibres and hence an isomorphism, by Nakayama and flatness. Composition zero is imposed on the maps of families themselves and is reflected by faithfulness. Apply this to the successive rows of a flag.
\end{proof}

\section{An autoequivalence on a Calabi--Yau threefold}\label{sec:cy}

There is a case where the higher Ext comparison continues in every degree, for a reason independent of the vanishing bound above. It concerns the evaluation operation on a fixed threefold. Neither the ruling embedding nor restriction to a surface enters this result.

\begin{prop}\label{prop:cy}
Let $X$ be a smooth connected complex projective threefold with $\omega_X\simeq\OO_X$ and $H^1(X,\OO_X)=0$. Fix a very ample polarization. For every finite list of nonzero Hilbert polynomials, one Fourier--Mukai autoequivalence of $D^b(\Coh X)$ induces all the identifications of Theorem~\ref{th:internal}. It can simultaneously induce such identifications for sheaves of length $l$ for every $l\ge1$. In the listed components stable sheaves are carried to slope-stable bundles. The autoequivalence preserves all graded Hom spaces and their compositions. The ranks of nonzero outputs can be required to exceed any given constant.
\end{prop}
\begin{proof}
By duality $H^2(\OO_X)=0$ and $H^3(\OO_X)=\CC$. The structure sheaf is spherical, since its self-Ext groups have just the two one-dimensional terms in degrees zero and three, and the required perfect pairings are Serre duality. Write $T_{\OO_X}$ for the spherical twist of Seidel and Thomas \cite[Proposition 2.10]{ST}. With the first projection the source, define
\[
 A_m(F)=T_{\OO_X}(F(m))[-1].
\]
Tensoring, the twist and shifting are autoequivalences. The sequence of the diagonal identifies the Fourier--Mukai kernel of $A_m$ with $I_\Delta\otimes p_1^*\OO_X(m)$. In fact the triangle reads
\[
 A_m(F)\longrightarrow R\Gamma(F(m))\otimes\OO_X
                 \longrightarrow F(m)\longrightarrow A_m(F)[1].
\]
If evaluation is surjective and higher cohomology vanishes, its first term is the sheaf $\km(F)$ in degree zero. The calculation on families uses the same triangle relative to the test scheme and Lemmas~\ref{lem:perfect} and \ref{lem:split}. In particular all the ordinary family maps are the ones used above.

Include the polynomial of one point with the prescribed list. Use three successive choices of twists as in Theorem~\ref{th:internal}. The first kernel of a point is its ideal, the next has local projective dimension at most one and the third is locally free. For arbitrary finite-length extensions the vanishings and generation needed at each step hold by induction. Indeed the sections of the quotient lift and the other two terms generate the extension. Each kernel operation then preserves the exact sequence. This is the argument of Lemma~\ref{lem:unbounded}, proved below independently of this proposition. Therefore the same operations also identify saturated open and closed components in every length by the inverse and extension arguments. The third twist can be made large enough to meet the rank bound for all simple factors in the finite list, including the transformed point family. The common autoequivalence is $A_{m_2}A_{m_1}A_{m_0}$.

On the numerical group the action of one step is
\[
           v\longmapsto\chi(v(m))[\OO_X]-v(m).
\]
Its sign follows from the shift by $-1$. The full graded comparison, including compatibility with compositions, follows by applying the equivalence to morphisms into shifts. The Euler pairing is preserved as well.
\end{proof}

\begin{cor}
The image of the length-one moduli space is a connected component of slope-stable bundles isomorphic to $X$. Its Behrend-weighted Euler characteristic is $-\chi_{\mathrm{top}}(X)$. More generally the weighted Euler characteristic of a projective stable component is unchanged by the comparison in Proposition~\ref{prop:cy}.
\end{cor}
\begin{proof}
The length-one moduli scheme is $X$, as follows from the graph description of such families in Chapter~\ref{ch:cut}. The Behrend function is intrinsic to a scheme and restricts under open immersions \cite{Behrend}. Its value on a smooth threefold is $(-1)^3$. The component assertion and invariance under isomorphisms give both conclusions.
\end{proof}

This calculation concerns the contribution of the indicated component. Other components with the same transformed polynomial may contribute. In the presence of strictly semistable sheaves a direct weighted Euler characteristic of the coarse space would also discard the extension and automorphism data used in generalized Donaldson--Thomas theory \cite{Joyce}.

\chapter{Rulings on a smooth hypersurface}\label{ch:ruling}

\section{A relation on each line}

Fix a projective scheme $W$ over $\CC$, with very ample $B$, and a positive integer $R$. Write $S=W\times\PP^1$ in this and the next chapter only, with $p:S\to W$ the projection. Choose $b>R$ and embed by $B^b\boxtimes\OO_{\PP^1}(1)$. Here $H$ denotes the hypersurface, with twists by $\OO_H(1)$. Enlarge the ambient projective space so that
\[
 N\ge6,\qquad n=N-1>\dim W+4 .
\]
The following variant of the construction by lines in \cite{Ganz} will be used for sheaves of all dimensions.

Write $S\subset\mathbf P^u\subset\mathbf P^N$, with $N$ as above and $N-u>\dim S$. Choose homogeneous forms $G_1,\ldots,G_s$ of one degree $a\ge1$ generating the ideal sheaf of $S$ in $\mathbf P^N$ after the appropriate twist. Such forms exist by Serre's theorem. For $D$ sufficiently large we choose
\[
F=\sum_{j=1}^s G_j A_j,\qquad \deg A_j=D,\qquad H=V(F).
\]
The following three open conditions, or open subsets implying them, can be imposed simultaneously in the affine space of tuples $(A_j)$.

\begin{itemize}
\item \textbf{Smoothness.} Outside $S$ the first jets of $F$ at any fixed point are unrestricted since some $G_j$ is a unit there in a local trivialization. A singularity there imposes $N+1$ conditions. At a point of $S$ the possible differentials span a space of dimension at least $N-u$, since the ideal contains the equations of the linear subspace. The values of the $A_j$ are freely variable at the point. Both bad incidences have dimension smaller than the parameter space. Smoothness implies geometric integrality here, since two positive-degree factors would meet. Adjunction gives ampleness of $K_H$ for $D+a>N+1$.
\item \textbf{Small curves.} Every integral curve of degree at most $R$ in $H$ lies in $S$. Indeed the integral curves of those degrees in $\mathbf P^N$ range through a finite-type parameter space. Their arithmetic genera are nonnegative and bounded above by the plane genus bound, by generic birational plane projection and finiteness of a nonconstant projective map of integral curves. Thus only finitely many Hilbert schemes are needed. On a fixed such curve outside $S$, pick $G_j$ nonzero at its generic point. Varying $A_j$ imposes at least $D+1$ independent conditions for vanishing of $F$ on the curve, by taking powers of two linear forms whose ratio is nonconstant. This exceeds the fixed parameter dimension for $D$ large. The incidences are constructible by the universal families, so the bad image has proper closure. Inside $S$, any curve projecting nontrivially to $W$ has degree at least $b$. Hence all integral curves of degree at most $R$ are ruling lines $L_w=\{w\}\times\mathbf P^1$.
\item \textbf{Independence along the rulings.} For every geometric $w$ require injectivity of
\[
H^0(L_w,\mathcal O(a))^{\oplus s}
 \xrightarrow{(A_1,\ldots,A_s)}
H^0(L_w,\mathcal O(a+D)).
\tag{L1}
\]
A fixed nonzero projective tuple in the source imposes at least $D+1$ independent conditions for a relation, since restriction to a line is surjective and multiplication by a nonzero section is injective. The choices of line and projective tuple have dimension at most $\dim W+s(a+1)-1$.

\end{itemize}
The incidence estimates prove simultaneous existence. Until we discuss exhaustion for bounded lengths we will need only (L1) and smoothness.

\section{Why the incidence bounds are uniform}

Fix the generators before increasing $D$. Using a common degree makes the rank test intrinsic on the line. In the product with the space of coefficients, the locus of relations is an incidence on the projectivization of the source bundle over $W$. Its projection is closed by properness. The bound $D+1>\dim W+s(a+1)-1$ excludes the whole bad image. A nonzero tuple may have common factors or some zero entries. Varying a single multiplier of a nonzero entry already gives the asserted lower bound.

For curves outside $S$ the finite union of parameter spaces is independent of $D$. To justify the genus bound, project a nonplanar integral curve to a plane from a general centre of codimension three. The centre misses the curve and meets the secants of only finitely many pairs of distinct points, because meeting a fixed line has codimension two in the space of centres. The map is finite by properness and finite fibres, and birational by generic injectivity in characteristic zero. The image has the original degree. The structure sheaf of the image injects into the finite pushforward with quotient of finite length. Thus its arithmetic genus is at least that of the original curve. Curves spanning a line or plane satisfy the same upper bound directly. Integral projective curves have nonnegative arithmetic genus. This proves finiteness of the required list of linear polynomials.

At a point of $S$, the differentials of the chosen generators span the image of the whole ideal in the cotangent space. When an ideal element is written as a linear combination, derivatives of the coefficients multiply generators vanishing at the point. This is enough even when $S$ has large tangent spaces. The lower bound on the dimension of the span comes from embedding the entire scheme, including its nilpotents, in a smaller linear space.

\section{An extension-closed image}\label{sec:phi}

Write $i:S\hookrightarrow H$ and put $\Phi E=i_*p^*E$. We claim that this exact fully faithful functor has extension-closed image and gives an open immersion on stacks of coherent sheaves.

On $W$, condition (L1) says that the morphism of vector bundles
\[
(p_*\mathcal O_S(a))^{\oplus s}\longrightarrow p_*\mathcal O_S(a+D)
\]
has full column rank everywhere. It is locally split injective, also on nonreduced $W$, by invertibility of maximal minors. Here $\mathcal O_S(t)$ denotes the ambient twist. For every coherent $U,V$ on $W$, the map
\[
\operatorname{Hom}_H(\Phi U,(\Phi V)(a))^{\oplus s}
  \longrightarrow \operatorname{Hom}_H(\Phi U,(\Phi V)(a+D))
\tag{L2}
\]
induced by the row $(A_j)$ is injective. Indeed, tensor the locally split injection with $V$ and apply $\operatorname{Hom}_W(U,-)$. Adjunction identifies the result with (L2), using the projection formula on the product. The calculation is unchanged after any extension of the ground field.

Exactness and full faithfulness of $\Phi$ follow from flatness of $p$, the closed immersion $i$ and $p_*p^*=\mathrm{id}$. They hold also on families. Consider an extension on $H$
\[
0\longrightarrow\Phi V\longrightarrow T\longrightarrow\Phi U\longrightarrow0 .
\]
Since multiplication by each $G_j$ kills both ends, it induces a map $\Phi U\to(\Phi V)(a)$. The equation $F=0$ says these maps are in the kernel of (L2). Thus they vanish and $T$ is a sheaf on $S$. On applying $p_*$ the sequence stays exact, since $R^1p_*p^*V=0$. Pulling back and using the counit gives $p^*p_*T\simeq T$ on $S$, by the isomorphism on the two ends. This proves extension closure. The same proof works over arbitrary parameter schemes for extensions of pulled-back families.

\section{Infinitesimal openness}

Work with a local Artinian $\CC$-algebra $A$ with residue field $\CC$, and a sheaf $T_A$ flat over $A$ on $H_A$ whose closed fibre is $\Phi E$. As a sheaf on $H$ after finite pushforward it has a filtration with successive quotients
\[
 \Phi E\otimes_\CC \mathfrak m_A^j/\mathfrak m_A^{j+1}.
\]
This follows by tensoring the ideal filtration with the flat family. Extension closure makes the whole sheaf $\Phi E'$ for some coherent $E'$ on $W$. Full faithfulness transports the action $A\to\End_H(\Phi E')$ to an action on $E'$, preserving products and the unit. This is exactly a coherent sheaf on $W_A$. Its flatness over $A$ can be checked after pullback to $S_A$ since $p$ is faithfully flat, and the closed immersion changes no $A$-module in the support. The resulting family recovers $T_A$ with its action. Full faithfulness gives the required specified identification on any smaller Artin quotient.

The functor is fully faithful on families by adjunction and locally of finite presentation on the locally finite type charts. Lemma~\ref{lem:open} proves openness. Consequently a flat family all of whose geometric fibres lie in the image descends, even if its base has nilpotents. This is the point where a comparison limited to first-order tangent spaces would leave a gap.

\begin{cor}\label{cor:extphi}
For any coherent $E,F$ on $W$ the maps
\[
 \Ext^i_W(E,F)\longrightarrow\Ext^i_H(\Phi E,\Phi F)
\]
are isomorphisms for $i=0,1$.
\end{cor}
\begin{proof}
Full faithfulness gives degree zero. Every extension upstairs comes from one downstairs by the argument with the $G_j$. An equivalence of extensions descends uniquely. Exactness and additivity respect the Baer sum.
\end{proof}

\chapter{Simpson and Hilbert loci on the hypersurface}\label{ch:simpson}

\section{Stability along a ruling}

For a Hilbert polynomial $P$ computed with $B$, put
\[
                P^\sharp(z)=(z+1)P(bz).
\]
The functor $\Phi$ has precisely this effect on polynomials by the product formula. We compare quotients first and then prove that $\Phi$ preserves and reflects Gieseker stability and semistability.

A quotient on $W$ gives a quotient on $H$ by composing with the restriction $\mathcal O_H^q\to i_*\mathcal O_S^q$. Conversely every map $\mathcal O_H^q\to\Phi E$ comes from a unique map $\mathcal O_W^q\to E$, and surjectivity is equivalent by faithful flatness. The same holds in families. Hence on Quot schemes the map is the inverse image of the open immersion of sheaf stacks. It is closed as well by projectivity of the source and separatedness of the target. Full faithfulness handles commuting diagrams of the quotients, so the description applies to flags with the specified terms.

For stability, first work on $S$ since pushforward by $i$ preserves the lattice of subsheaves and the Hilbert polynomial. A pure sheaf $E$ on $W$ pulls back to a pure sheaf with dimension increased by one. This follows on the affine charts from the description of associated primes under polynomial extension. The polynomial becomes $P^\sharp$ by the product formula. The transformation preserves and reflects order and equality of reduced Hilbert polynomials for sheaves of the same dimension, since it rescales the leading coefficient by a common positive factor and multiplies values at $bm$ by $m+1$. Consequently instability downstairs implies instability upstairs, and the analogous statement holds for failure of stability.

Suppose now that $E$ is semistable. If $p^*E$ were unstable, its first Harder--Narasimhan term would be invariant under the action on the second factor by $\operatorname{PGL}_2$. The polarization is preserved up to isomorphism. Every such invariant subsheaf of $p^*E$ is $p^*E'$ for a subsheaf $E'\subset E$. Indeed its translates define a morphism from the reduced group to the Quot scheme of $p^*E$, constant on all closed points and hence constant as a morphism. The resulting equality of subsheaves on the product with the group may be pulled back along local sections of $\operatorname{PGL}_2\to\mathbf P^1$ sending a fixed point to a varying point. This identifies the quotient with the pullback of its restriction at the fixed point, compatibly with the quotient map. Thus a destabilizing term would contradict semistability of $E$.

If $E$ is stable, apply the same argument to the socle of $p^*E$ in the finite-length category of semistable sheaves with its reduced polynomial. This is its canonical maximal polystable subsheaf of the same reduced polynomial. It must be the whole pullback by stability downstairs. A polystable object with endomorphism ring $\mathbb C$ is stable, and full faithfulness gives precisely that endomorphism ring. This proves both claims on stability.

For the socle argument, the sum of all simple subobjects exists as a finite sum by finite length. A new simple object is either contained in a previous sum or meets it trivially. The sum is thus semisimple, nonzero and intrinsic. If it descended to a proper $E'$, equality of reduced polynomials would contradict stability downstairs. For the equivariance argument one may take sections of the map from the group to the line on the two usual affine charts by completing a nonzero column to an invertible matrix. Pulling back the universal quotient identifies the maps themselves, so the descended subobjects agree on overlaps. This use of the reduced group is valid even for a nonreduced $W$.

\begin{thm}\label{th:rul}
With $H$ fixed as in Chapter~\ref{ch:ruling}, for every $P$ the following maps are open and closed immersions.
\begin{align*}
 \MM_W(P)&\longrightarrow\MM_H(P^\sharp),\\
 M_W(P)&\longrightarrow M_H(P^\sharp),\\
 \Quot_W(\OO_W^q,P)&\longrightarrow\Quot_H(\OO_H^q,P^\sharp).
\end{align*}
The first is saturated and $q\ge1$ is arbitrary. For $P=r$ constant with $1\le r\le R$ they are isomorphisms onto the entire targets.
\end{thm}
\begin{proof}[Proof of the component assertions]
The Quot assertion follows from the comparison of quotient maps and projectivity. For semistable sheaves the morphism of stacks is open by Chapter~\ref{ch:ruling} and reflection of semistability. The Jordan--Hölder factors are carried to stable factors with proportional polynomials. All extensions of these factors stay in the essential image. Such a succession of extensions is semistable downstairs as well. The polynomial transformation is injective. Thus saturation holds in the specified polynomial, and Proposition~\ref{prop:sat} proves the first two assertions.
\end{proof}

\section{Exhaustion for bounded lengths}

We prove that no other objects occur for the polynomials $r(m+1)$ with $1\le r\le R$. All one-dimensional components of a geometric support are then disjoint ruling lines, by the small-curves condition and positivity of multiplicities in the leading coefficient.

Fix such a line $L=L_w$. Its conormal bundle $N^*_{L/H}$ is globally generated. In fact a section of $N_{L/H}(-1)$ defines a map from the conormal sheaf of $L$ in $H$ to $\mathcal O_L(-1)$. Its values on the equations $G_j$ give a tuple of sections of $\mathcal O_L(a-1)$ with relation $(A_j)$. Multiplying by a nonzero linear form reduces to (L1), so these values vanish. The map factors through the conormal of $L$ in $S$, which is a trivial bundle with fibre $\mathfrak m_w/\mathfrak m_w^2$. Such a map is zero. By splitting on $\mathbf P^1$, the vanishing $H^0(N_{L/H}(-1))=0$ proves global generation of the dual.

Split a sheaf $T$ with the prescribed polynomial according to its disjoint support components, separating any isolated points. For the part $T_L$ on $L$, let $J$ be its line ideal in $H$, and put $Q=T_L/JT_L$. The finite filtration by powers of $J$ has layers admitting surjections
\[
Q\otimes\operatorname{Sym}^k N^*_{L/H}
   \twoheadrightarrow J^kT_L/J^{k+1}T_L .
\]
If $T$ is a quotient of a trivial bundle then $Q$ is globally generated. If $T$ is instead pure semistable, each line-bundle summand of $Q$ modulo torsion is a quotient of $T$ and has reduced polynomial at least $m+1$. Thus it has nonnegative degree. A sheaf on $\mathbf P^1$ splits as its torsion plus a vector bundle, so again $Q$ is globally generated.

All layers are therefore globally generated. Each has Euler characteristic at least its rank, with equality precisely for a sum of copies of $\mathcal O_L$, allowing the zero sum. Isolated points contribute strictly positive Euler characteristic. Since $\chi(T)=r$ is the sum of the ranks, there are no isolated points and every layer is a sum of copies of $\mathcal O_L=\Phi(k(w))$. Extension closure gives $T=\Phi E$. The polynomial forces $E$ to have length $r$. This proves surjectivity on geometric points and therefore the asserted isomorphisms, since the immersions were already open and closed.

The proof also describes the image for arbitrary $r$ on sheaves of this polynomial whose support is a finite union of rulings. In the quotient problem it suffices that all positive-dimensional support components be rulings. The Euler characteristic argument eliminates the remaining zero-dimensional contributions.

Here splitting of bundles on the projective line is used only on reduced geometric lines \cite{Groth}. The conormal sequence for $L\subset S\subset H$ is right exact even if $S$ is singular. Thus killing the classes of the generators of the ideal of $S$ indeed gives the factorization used above. For a quotient, the isomorphism $T=\Phi E$ recovers the map from $\OO_W^q$ as well as the sheaf. This finishes Theorem~\ref{th:rul}.

\section{A rank-one alternative}

The same Hilbert schemes occur in moduli of sheaves of full support. Take $\dim H\ge\dim W+4$, as one may in the construction. For each polynomial $P$ occurring on the Hilbert scheme of $W$, let $Q=P_{\mathcal O_H}-P^\sharp$. Then
\[
\operatorname{Hilb}^{P}(W)\ \hookrightarrow\
\operatorname{Hilb}^{P^\sharp}(H)\ \simeq\ M_H(Q)
\]
is open and closed, and is an isomorphism if $P=r$ with $1\le r\le R$. Every sheaf in the right-hand moduli space is rank-one torsion-free, stable, with trivial determinant. In particular, taking $r=1$ exhibits \textbf{any projective scheme as an entire moduli scheme of stable rank-one torsion-free sheaves on a smooth hypersurface}.

Indeed every subscheme with polynomial $P^\sharp$ has codimension at least three. Its ideal sheaf is torsion-free of rank one and stable, since a proper nonzero subsheaf has the same rank and a nonzero torsion quotient. Conversely a pure sheaf with polynomial $Q$ has full support and rank one by the leading coefficient, and is torsion-free by purity. Its reflexive hull is a line bundle because $H$ is smooth, and the cokernel of the hull map is supported in codimension at least two. By the Grothendieck--Lefschetz theorem $\operatorname{Pic}(H)=\mathbb Z[\mathcal O_H(1)]$. The coefficient one below the leading one in $Q$ equals that for $\mathcal O_H$ and determines the twist of the hull, which is therefore zero. This gives the ideal sheaf of a unique subscheme $Z$ with the required polynomial.

Here is the family argument. For every such $Z$ we have
\[
\operatorname{Hom}_H(I_Z,\mathcal O_H)=\mathbb C,\qquad
\operatorname{Ext}^1_H(I_Z,\mathcal O_H)=0.
\]
Indeed $\operatorname{Ext}^j_H(\mathcal O_Z,\mathcal O_H)=0$ for $j<3$ by Serre duality and the dimension of $Z$, and $H^1(H,\mathcal O_H)=0$ by the hypersurface sequence. For a flat family $E$ over $T$ the relative Hom to $\mathcal O_{H\times T}$, pushed to $T$, is therefore a line bundle $L$ commuting with base change. To see this on Noetherian charts, the derived relative Hom followed by proper pushforward is perfect and commutes with derived base change, since $H$ is smooth projective and $E$ is flat over $T$. Locally split off unit entries of the differentials of a finite free complex at the point in question. The remaining terms in degrees $-1$ and $1$ vanish and degree zero has rank one by the fibre calculation. These calculations on charts suffice by pullback from the stack of stable sheaves.

Evaluation $E\otimes L\to\mathcal O_{H\times T}$, with $L$ pulled back, is fibrewise the ideal inclusion up to scalar. The local criterion of flatness makes it injective with flat cokernel. This construction is inverse to forming the universal ideal, up to tensoring a family by a line bundle from the base. More precisely the stable stack is the product of the Hilbert scheme with the classifying stack of line bundles. Its moduli scheme is therefore the indicated Hilbert scheme, including any nilpotents.

This argument gives a second route from $\Hilb^1(W)$ to the stable-bundle theorem and will be useful in the moving construction. Exhaustion refers here to torsion-free sheaves on the hypersurface. Once we pass to bundles, other components of the new polynomial can occur.

\section{Choosing twists on one hypersurface}

A single smooth $H$ works simultaneously for all Hilbert polynomials on $W$. For each $P$, apply Theorem~\ref{th:internal} on $H$ to $P^\sharp$, restricting the resulting stack isomorphism to the saturated open and closed image of Theorem~\ref{th:rul}. The new component union consists of vector bundles with slope-stable factors. The condition $H^1(H,\OO_H)=0$ follows from the hypersurface sequence and the intermediate cohomology vanishing of projective space. For a finite list use one sequence of twists on the finitely many bounded sets. This also works for the rank-one components just constructed. Thus every $\Hilb^P(W)$ can be carried to a component union consisting entirely of slope-stable bundles, with the universal family obtained from the universal ideal. At the hypersurface stage there is no bound on the number of polynomials if we let the twists vary. In passing to one surface we fix a finite list, except in the uniform situation of Chapter~\ref{ch:points}.

\chapter{Restriction and the last obstruction map}\label{ch:rest}

\section{A restriction lemma}

Let $X$ be smooth, connected and projective of dimension $n\ge3$ with very ample polarization $A$. Suppose we have a bounded, finite-type, saturated open and closed substack $\mathcal U\subset\mathcal M_X(P)$, consisting of vector bundles. Saturation means that the whole S-equivalence class of each object belongs to the substack. Assume all stable factors in Jordan--Hölder filtrations are themselves \textbf{slope-stable bundles}. These factors range over a bounded family, since they have the same reduced polynomial and bounded ranks. Subquotients in these filtrations are bundles as extensions of bundles.

\begin{lem}\label{lem:restriction} For all sufficiently large $d$, restriction to any smooth connected divisor $D\in |A^d|$ gives an open and closed immersion
\[
\mathcal U\to\mathcal M_D\big(P(t)-P(t-d)\big)
\]
with saturated image. It also induces an open and closed immersion on the projective moduli schemes. Stable factors stay slope-stable.

\end{lem}
\begin{proof} First take $d$ large enough to apply Langer's effective restriction theorem \cite[Theorem 5.2]{Langer} to all stable factors of rank at least two. Its bound is uniform since the ranks and numerical discriminant intersections are bounded, the polarization is fixed, and the restrictions of vector bundles are torsion-free. Line bundles restrict to line bundles. The restricted filtrations remain exact. Every factor has polynomial transformed by the same difference operator, so all reduced polynomials still agree. The restricted filtrations are therefore Jordan--Hölder filtrations.

For any two bundles $E,F$ in our bounded families, including factors and the terms of these filtrations, require
\[
H^i(X,E^\vee\otimes F\otimes A^{-d})=0,\qquad i=0,1,2.
\tag{D1}
\]
This follows by duality and uniform Serre vanishing since $n-i>0$. Thus
\[
\operatorname{Ext}^i_X(E,F)\longrightarrow
\operatorname{Ext}^i_D(E|_D,F|_D)
\tag{D2}
\]
is an isomorphism for $i=0,1$ and injective for $i=2$. Only injectivity is needed in degree two. This is what permits the last cut from a threefold to a surface.

The Hom isomorphism holds on arbitrary flat families in the range. Indeed on Noetherian charts the derived relative pushforward of the negative twist in (D1) is perfect and has derived base change. The vanishing on fibres in degrees zero and one, with no negative cohomology, gives local representatives with no terms in those degrees or below, by splitting unit entries. Therefore the relative spaces of maps agree after arbitrary base change by the restriction triangle. In particular isomorphisms and their inverses extend uniquely. Restriction is a monomorphism of stacks.

To see formal étaleness, take a small extension of local Artinian algebras and a lift on $D$ of the restriction of a given bundle on $X$. Deformations of a bundle $E$ have obstruction in $\operatorname{Ext}^2(E,E)$ tensored with the small-extension kernel, with lifts when they exist forming a torsor under $\operatorname{Ext}^1$ after fixing the reduction. These facts and compatibility with restriction follow by lifting transition matrices on an affine trivializing cover. Failure of the cocycle identity on triple intersections gives the obstruction, and differences of lifts give the degree-one classes. On $D$ the obstruction vanishes, hence by (D2) it vanishes on $X$. Adjust the lift on $X$ by the degree-one isomorphism to obtain the specified lift on $D$. The open source conditions persist under small extensions. The monomorphism is therefore an open immersion by the infinitesimal criterion for étaleness on finite-type charts.

To prove saturation, take any object on $D$ S-equivalent to a restriction. Its stable factors are the restricted stable factors of the original bundle. Since all are bundles, every successive extension is again a bundle. Reconstruct the filtration upstairs in its chosen order. At each step the isomorphism of $\operatorname{Ext}^1$ in (D2) provides the extension. In making the uniform choice in (D1) one includes all semistable bundles with this reduced polynomial and bounded ranks, a bounded family, so the intermediate extensions are covered even when the filtration order changes. The reconstructed object is S-equivalent to the given object upstairs and belongs to $\mathcal U$ by its saturation. This proves saturation of the image.

Finally the source moduli scheme is proper as an open and closed part of the projective Simpson scheme. Its image in the target moduli scheme is closed, and its inverse image on the target stack equals the open image on underlying points by saturation. The good quotient topology gives openness on the moduli scheme. Restriction of a good quotient to a saturated open and closed subset is a good quotient there. Hence uniqueness identifies the source moduli scheme with this whole open and closed subscheme. \end{proof}

\section{Checking the numerical and cohomological bounds}

We spell out the characteristic-zero specialization used here. Set $a=A^n$, and for a rank-$r$ factor $E$ set
\[
 \Delta_A(E)=
 (2r c_2(E)-(r-1)c_1(E)^2)A^{n-2}.
\]
For $r\ge2$ a sufficient strict bound in \cite[Theorem 5.2]{Langer} is
\[
 d>\frac{r-1}{r}\Delta_A(E)+\frac{1}{a r(r-1)} .
\]
The term depending on positive characteristic in that theorem is zero here. All polarizing divisors there are taken equal to $A$, and the smooth divisor is normal. We use the version applying to every such divisor with torsion-free restriction. A general-divisor assertion for each individual bundle would not by itself choose a single divisor for an entire family.

For a bounded family of bundles, dualization and tensor product give another bounded family on the product of parameter spaces. Duality expresses the dual of the group in (D1) as
\[
 H^{n-i}(X,F^\vee\otimes E\otimes\omega_X(d)).
\]
For $i=2$ on a threefold the exponent is still positive. Relative Serre vanishing in a bounded family gives a common bound. If the vanishing is known for pairs of stable factors, it also holds for every pair of iterated extensions of them, irrespective of length. Indeed filter the first bundle, dualize the filtration, and tensor with a filtration of the second. All quotients are locally free, so exactness is preserved. Successive applications of the long exact sequence prove the claim.

\section{The obstruction calculation on charts}\label{sec:cech}

To make precise the formal lifting step, let $A'\to A$ be a small extension with kernel $J$ killed by the maximal ideal. Allow $X_{A'}$ and $D_{A'}$ to be specified flat lifts of the ambient space and the divisor, with $D_{A'}$ a relative Cartier divisor. Let $E_A$ be the ambient bundle with special fibre $E$. Choose an affine open cover of $X_{A'}$ on which the reductions of $E_A$ are free. Lift a frame locally across the nilpotent thickenings, or shrink the affines to trivialize $E_A$. The separatedness of $X_{A'}$ gives affine intersections. Sections of the structure sheaf on them lift across $A'\to A$ by affineness, and invertibility is preserved under nilpotent lifting.

Lift the transition matrices to $g'_{ij}$ with $g'_{ji}=(g'_{ij})^{-1}$. The defect
\[
             g'_{ij}g'_{jk}g'_{ki}-1
\]
has entries in $J\OO_{X_{A'}}=\OO_X\otimes J$ by flatness. Use the $i$th frame to read it as an endomorphism. Comparing the two associations of a fourfold chain of transition maps yields the Čech cocycle identity, since conjugation on a $J$-valued entry uses only the reduced matrices. Changing a lift by a matrix $1+c_{ij}$ changes the defect by a coboundary, as all products of two corrections vanish. Thus a vanishing class in $H^2(\End E)\otimes J$ is equivalent to the existence of an ambient lift. With a fixed reduction, differences of two lifts give one-cocycles and changes of frames give zero-cochains.

Intersect the same affine cover with $D_{A'}$. These intersections are affine and the defects are exactly the reductions of the matrices above. The kernel ideal restricts by the map $\OO_X\otimes J\to\OO_D\otimes J$ because $D_{A'}$ is flat. This proves compatibility of obstructions even when the defining equation of the divisor moves. A given lift on the divisor makes the ambient obstruction zero by degree-two injectivity. Choose an ambient lift and use degree-one surjectivity to match the given lift with its identification on reduction. Degree zero controls automorphisms. For the monomorphism on families, the vanishing range in Lemma~\ref{lem:split} gives the claimed base change for maps without any local constancy assumption on the dimension of $\Hom(E,F)$.

At a surface cut, surjectivity of the obstruction map would generally impose a much stronger condition. The proof uses only that an obstruction which dies on the divisor was already zero. This distinction permits the negative expected dimensions in Chapter~\ref{ch:num}.

\section{Transport of extension diagrams}

For later use, suppose the terms of a short exact sequence on the divisor are restrictions and the end terms come from the indicated semistable category. Lift its class by the degree-one isomorphism. The lifted extension is locally free and semistable because its factors are. Its restriction is isomorphic to the middle term with the specified maps. By the comparison of Hom, this isomorphism and its inverse lift when both middle terms are given as restrictions. Thus an exact sequence of restrictions of maps reflects exactness upstairs in the indicated category. This also proves the assertion fibrewise in families. The flatness criterion used at the end of Chapter~\ref{ch:inverse} handles the scheme parameters. In particular one need not select Jordan--Hölder filtrations globally on the family.

\chapter{A simply connected surface with ample cotangent bundle}\label{ch:cut}

\section{The simultaneous choice of divisors}

Return to the hypersurface $H\subset\PP^N$ of Chapter~\ref{ch:ruling}. Write $R_W=W\times\PP^1\subset H$ for the union of the rulings with its prescribed structure. From now on $S$ denotes the final surface. We use the finite list of saturated component unions obtained on $H$ in Chapter~\ref{ch:simpson}, including whichever rank-one constructions are needed. Take the evaluation steps until all the terms are bundles, and if necessary take one extra step to ensure that all desired stable ranks are at least two.

Cut successively by $N-3$ general ambient hypersurfaces of degrees $d_1,\ldots,d_{N-3}$ chosen sufficiently large at each step. The last dimension is two. The restriction lemma preserves all the indicated components at every step, and its bounds may be imposed for the finite list simultaneously. The bounds at each step can also be imposed over the family of previous smooth partial intersections of the already fixed degrees. The bundles to be restricted and their stable factors come by restriction of bounded families on $H$, so their restrictions and all pairs of them form bounded families over the finite-type parameter space of previous cuts. Their numerical intersections are bounded and relative Serre vanishing gives uniform bounds for (D1). For lifting reordered extensions it suffices to include upstairs all orders of successive extensions of the original bounded family of factors, with length bounded by rank. These form bounded families, either by the semistable polynomial bound or by successive extension stacks. Each such extension on $H$ restricts to the corresponding intermediate terms wherever needed, by the same degree-one comparison at the preceding cuts. Equivalently one can include at each stage all semistable bundles of the finitely many intermediate polynomials in the relative moduli over the previous cuts. Thus degrees can be fixed before taking the general tuple of hypersurfaces.

By Xie's theorem on ample cotangent bundles \cite[Theorem 1.2]{Xie}, the intersection $B$ of the $N-3$ \textbf{additional} general hypersurfaces in $\mathbf P^N$ has ample cotangent bundle once all the degrees are sufficiently high, since $N-3\ge N/2$. The degrees may grow successively. The starting equation of $H$ is allowed to be special. The surface $S=H\cap B$ is smooth by Bertini and its cotangent bundle is a quotient of $\Omega_B^1|_S$, hence ample.

The Lefschetz theorems preserve trivial fundamental group through the last cut and preserve the Picard group through the threefold stage. On the last smooth threefold the canonical bundle is ample by adjunction. For large final degree the cutting line bundle is the product of two very ample line bundles and its tensor product with the canonical bundle has a nonzero section. The Noether--Lefschetz theorem of Brevik and Nollet \cite[Theorem 1]{BN} makes restriction of the Picard group an isomorphism for a very general last divisor. Ambient equations give the complete system there by the complete intersection resolution, or by increasing the last degree and applying Serre vanishing. This very general choice is compatible with the open conditions on the tuple by taking the earlier equations general first. We obtain $\operatorname{Pic}(S)=\mathbb Z[\mathcal O_S(1)]$. Numerical Chern invariants and the determinant are fixed by the common Hilbert polynomial on this surface by Riemann--Roch. 

More explicitly, for any chosen sequence of the first $k$ degrees take the open of the product of the corresponding projective spaces on which all the successive intersections with $H$ are smooth of the expected dimension. On the universal partial intersection the restrictions of the bundles are still locally free. The finitely many stable families can be parametrized by finite-type charts, without a universal family on their coarse spaces. Pullbacks of those charts give the families of pairs used for the next vanishing. Their fibre dimension and degrees are the fixed ones for this step. The relative dualizing bundle is a line bundle by smoothness. This gives a bound for the next degree before fixing equations. We may increase each degree beyond both the bound in \cite{Xie} and the degree of $H$. See also Brotbek and Darondeau \cite{BD} on positivity for complete intersections.

We may impose one more open condition. If $Y$ is the threefold just before the last cut, then $Y\cap R_W$ is empty since
\[
                   3+\dim R_W<n .
\]
Indeed each additional equation vanishing at a given point of $R_W$ is one independent linear condition in its own parameter space, and there are $n-3$ equations before the last one. Properness of the incidence makes avoidance open. It suffices to miss the underlying set to have empty scheme-theoretic intersection. We can therefore restrict resolutions which are locally split off $R_W$.

\section{Lefschetz conditions and quantifiers}

The topological Lefschetz hyperplane theorem applies successively to smooth ample divisors, with the map on fundamental groups an isomorphism down to the surface. For the Picard groups through dimension three one can also use the integral cohomological Lefschetz theorem in degree two and the exponential sequence. The relevant $H^1(\OO)$ and $H^2(\OO)$ vanish in dimensions at least three by the complete intersection resolution. Compare \cite{Laz,SGA}. At the last step $A^d=A\otimes A^{d-1}$ on $Y$ has both factors very ample for $d\ge2$. The adjunction formula gives $\omega_Y=A^k$ with $k>0$ in our degree range. These are the exact hypotheses needed in \cite[Theorem 1]{BN}.

The positive cotangent condition concerns a general tuple of the additional equations in ambient space. The subset of earlier tuples admitting a nonempty open of last equations with all the open conditions is itself nonempty open, since projection from a product of projective spaces is open. Fix an earlier tuple in it. The last linear system maps onto the complete system on $Y$ by the Koszul resolution of the complete intersection ideal and the intermediate vanishings for line bundles on projective space. Thus the inverse image of a very general last divisor condition contains the complement of a countable union of proper closed subsets in the domain of this map. Over $\CC$ this meets the required nonempty open. This order matters because the distinguished equation defining $H$ need not be general.

\section{Proofs of the component statements}

\begin{proof}[Proof of Theorem~\ref{th:list}]
Use Theorem~\ref{th:rul}, then Theorem~\ref{th:internal} with its common twists, and the restriction lemma of Chapter~\ref{ch:rest} at each cut. If a polynomial was $P$ on $W$, the resulting one is
\[
 Q_P=\partial_{d_{N-3}}\cdots\partial_{d_1}
       \mathcal T_{m_{k-1}}\cdots\mathcal T_{m_0}P^\sharp ,
 \qquad \partial_d f(z)=f(z)-f(z-d).
\]
The twists precede all cuts. Each operation preserves proportionality. A stable object yields a slope-stable bundle. A strictly semistable object has a nontrivial filtration by stable factors of the same reduced polynomial, retained by every step. It cannot yield a slope-stable bundle. The arguments on maps and flags give the remaining assertions.
\end{proof}

\begin{proof}[Geometric part of Theorem~\ref{th:main}]
One can apply Theorem~\ref{th:list} to length one, since a family of length-one sheaves on $W$ is a graph with a line bundle. The support is proper and quasi-finite over the parameter scheme and hence finite. The pushforward is a line bundle. Locally in an affine neighbourhood of the support point the action of the coordinate ring on this line bundle gives a map into the parameter ring. These maps glue to the graph morphism, recovering the sheaf. This proves the assertion also over nonreduced parameters.

We choose instead the equivalent starting parameter scheme $\Hilb^1(W)=W$ and the family of ideals of the ruling lines on $H$. By Chapter~\ref{ch:simpson} it gives an entire rank-one moduli scheme with a section of its stable gerbe. Apply the successive evaluations and cuts. The section is carried forward as an actual family, and the stack equivalences identify it with a universal family over the resulting component union. The numerical choices are made next.
\end{proof}

The two routes have the same starting parameter scheme. Their final polynomials may differ. The ideal route will make the initial value of the class computation particularly simple.

\chapter{Universal classes and expected dimension}\label{ch:num}

\section{An integral computation over a singular scheme}

Let $L$ be the given polarization of $W$ and take $B=L$ in the ruling construction. Write $\mathcal L\subset H\times W$ for the universal line. Its map to $W$ identifies it with $W\times\PP^1$, and the restriction of the hyperplane bundle from $H$ is $L^b\boxtimes\OO_{\PP^1}(1)$ on this product. On $H\times W$ put
\[
 D_{ij}=\OO_H(i)\boxtimes L^j,\qquad
 T_{ij}=D_{ij}\otimes\OO_{\mathcal L}.
\]
All these sheaves are perfect. Indeed the second type is flat over $W$ with fibres on the smooth variety $H$ and Lemma~\ref{lem:perfect} applies locally on the product. This argument permits $W$ to be nonreduced. We use the group of perfect complexes, equivalently the group of vector bundles here since the schemes have ample line bundles. We never identify it with the group of coherent sheaves on a singular scheme.

Let $p:H\times W\to W$. In $K^0(W)$ we have
\begin{align*}
 [Rp_*D_{ij}]&=\chi(\OO_H(i))[L^j],\\
 [Rp_*T_{ij}]&=(i+1)[L^{bi+j}].
\end{align*}
The second equality uses the Euler characteristic of $\OO_{\PP^1}(i)$ and holds also for $i<0$. The initial family $\mathcal E_0=I_{\mathcal L}$ has class $[D_{00}]-[T_{00}]$. For a sequence of twists $m_i$ define
\[
 V_i=p_*(\mathcal E_i(m_i)),\qquad
 \mathcal E_{i+1}=\ker(p^*V_i\to\mathcal E_i(m_i)).
\]
The chosen vanishings identify $V_i$ with the derived pushforward in degree zero. Twists preserve the span of the two types of classes, and the two formulas for $Rp_*$ take that span into the span of powers of $L$. By induction every $\mathcal E_i$ has class in the stated two-type span.

Restrict now to $S\times W$. The pullback in $K^0$ is derived. The supports of all $T_{ij}$ miss this product, so those terms vanish, and the last family is already locally free. Consequently
\begin{equation}\label{eq:univ}
 [\mathcal E]=\sum_{u,v} n_{uv}[A^u\boxtimes L^v],
 \qquad n_{uv}\in\ZZ
\end{equation}
with finite support. All fibres have the same class. In particular their total Chern classes agree integrally in the Chow ring of $S$, by multiplicativity of the total Chern class on virtual differences.

\section{A numerical recursion}

Write $P_H(z)=\chi(\OO_H(z))$ and let $P_i$ denote the polynomial on $H$ at step $i$. For a hypersurface of degree $e$ in $\PP^N$ the initial data and recursion are
\begin{align*}
 P_H(z)&=\binom{z+N}{N}-\binom{z+N-e}{N},\\
 P_0(z)&=P_H(z)-(z+1),\qquad v_i=P_i(m_i),\\
 P_{i+1}(z)&=v_i P_H(z)-P_i(z+m_i).
\end{align*}
All binomials stand for polynomials. Let $h=c_1(A)$ on the surface. Record the fibre Chern character as $r_i+a_i h+c_i h^2/2$. Since the original line misses the surface the initial triple is $(1,0,0)$. The sequences are locally split there and give
\begin{align}
 r_{i+1}&=v_i-r_i,\nonumber\\
 a_{i+1}&=-a_i-m_i r_i,\label{eq:rec}\\
 c_{i+1}&=-c_i-2m_i a_i-m_i^2 r_i.\nonumber
\end{align}
In particular the last discriminant is $(a_i^2-r_i c_i)h^2$. The integer ranks and coefficients are independent of the cutting degrees. The integral assertion \eqref{eq:univ} precedes this rational Chern character calculation, so it does not rely on detecting torsion by Chern characters.

\section{The last degree}

Let $Y$ be the smooth threefold just before the final cut, with hyperplane class $h_Y$, and let $S$ have class $d h_Y$. For a stable rank-$r$ bundle $E$ the trace map splits because the characteristic is zero. Simplicity gives $H^0(\End_0 E)=0$, and $H^1(\OO_S)=0$. Riemann--Roch therefore gives the complex virtual dimension with fixed determinant as
\begin{align*}
 h^1(\End_0 E)-h^2(\End_0 E)
 &= -\chi(\End_0 E)\\
 &=\int_S\big(2r c_2(E)-(r-1)c_1(E)^2\big)\\
 &\hspace{1em}-(r^2-1)\chi(\OO_S).
\end{align*}
Indeed $\ch_2(\End E)=(r-1)c_1(E)^2-2r c_2(E)$ and its first Chern class vanishes. Subtracting the trace removes one copy of $\chi(\OO_S)$.

Put $D_Y=\int_Y h_Y^3$. The integral on the right is $(a_i^2-r_i c_i)dD_Y$ at the last step $i$. The hypersurface exact sequence on $Y$ gives
\[
 \chi(\OO_S)=\chi(\OO_Y)-\chi(\OO_Y(-d))
             =D_Yd^3/6+O(d^2).
\]
The polynomial depends only on the already fixed multidegree. Thus for $r\ge2$ the leading term of the expected dimension is $-(r^2-1)D_Yd^3/6$. We may impose the desired strict inequality before taking the open and very general choices of equations. This completes Theorem~\ref{th:main}.

The calculation is compatible with positive lower bounds on discriminants. For example, the bound proposed by Alderliefste \cite{Ald} is of the form $\Delta(E)\ge\sigma(S)r^2$ for a fixed simply connected Kähler surface. Our final-degree limit varies the surface, keeps the rank fixed and compares the discriminant with $\chi(\OO_S)$. No discriminant-gap assertion is used here.

\section{Prescribing a determinant polarization}

\begin{prop}\label{prop:pol}
The realization of Theorem~\ref{th:main} can be made so that a determinant polarization of $M_S(Q)$ restricts to a positive tensor power of the prescribed ample line bundle on $W$.
\end{prop}
\begin{proof}
Replace the given ample line bundle by a very ample power $L$ at the outset. For $s\gg t\gg0$ write $U_j=p_{W*}(\mathcal E(j))$ for $j=t,s$, using the projection from $S\times W$. The Kronecker module construction of \cite[Propositions 6.7 and 7.5, Section 7]{ACK} gives a polarization whose restriction, up to a common positive power, is
\[
       (\det U_s)^{Q(t)}\otimes(\det U_t)^{-Q(s)} .
\]
Indeed the two coefficient spaces are the sections at $t,s$, and the weight of the determinant has exponents $-Q(s),Q(t)$ on them. Changing a universal family by a base line bundle cancels in this expression. The GIT character can be multiplied by a positive integer to descend an ample bundle. The closed embedding in characteristic zero makes its pullback ample.

By \eqref{eq:univ} the class of $U_j$ is the sum of $n_{uv}\chi(A^{u+j})[L^v]$. Taking determinants expresses the displayed line as $L^m$ with
\[
 m=\sum_{u,v}vn_{uv}
 \big(Q(t)\chi(A^{u+s})-Q(s)\chi(A^{u+t})\big).
\]
This is an isomorphism of line bundles, even when $\Pic^0(W)$ is nontrivial. If $W$ has a positive-dimensional component, restriction to a projective integral curve forces the exponent to be positive. On a zero-dimensional scheme every invertible sheaf is trivial. This proves the assertion in either case.
\end{proof}

\begin{cor}
For smooth projective $W$ of positive dimension and a chosen ample line bundle $L$ the universal family just constructed has rational Künneth components of its Chern character generating precisely $\mathbb Q[c_1(L)]$ as a subalgebra of $H^*(W,\mathbb Q)$.
\end{cor}
\begin{proof}
Containment follows from \eqref{eq:univ}. Conversely Grothendieck--Riemann--Roch applied to the two pushforwards in Proposition~\ref{prop:pol} expresses the first Chern class of the determinant polarization as a linear combination of these components. It is a nonzero rational multiple of $c_1(L)$.
\end{proof}
For example, if $W$ is a curve of positive genus, none of its nonzero degree-one rational cohomology is generated this way. Compare Markman's generation theorem \cite{Markman} under the hypothesis of an effective or trivial anticanonical bundle. Our surface has ample canonical bundle.

\chapter{A linear system encoding a projective morphism}\label{ch:params}

\section{Putting the parameters into the equation}

Fix a projective morphism $W\to\AAf^m$ as in Theorem~\ref{th:relative}. Use $u_1,\ldots,u_m$ on the target. The key point is to reserve a single defining equation for all moving data. We carry out the remaining cuts by fixed equations.

Embed $W\subset\mathbf P^p\times\mathbb A^m$ over the base. Take its scheme-theoretic closure $\overline W\subset\mathbf P^p\times\mathbf P^m$ in the second compactification, with homogeneous coordinates $y_0,\ldots,y_m$ there. Embed
\[
\mathbf P^p\times\mathbf P^m\times\mathbf P^1
   \ \subset\ \mathbf P^v\ \subset\ \mathbf P^N
\]
by $\mathcal O(2,2,1)$ followed by linear inclusion. Write $n=N-1$ and choose $N\ge6$ so large that $n>\dim W_0+4$ and $N-v>\dim W_0+1$.

In $\mathbf P^N\times\mathbb A^m$ impose first the fixed equations of $\overline W\times\mathbf P^1$ and then
\[
y_i-u_i y_0=0,\qquad 1\le i\le m,
\]
where $u_i$ are the affine parameters. These equations describe precisely $R=W\times\mathbf P^1$ over the base. Indeed their graph lies entirely in $y_0\ne0$. To write the latter equations in the ambient coordinates multiply each by all monomials of multidegree $(2,1,1)$. This preserves generation of the ideal sheaf on the product and gives linear ambient forms. The fixed ideal is generated in a common sufficiently large degree $a$. Multiplying the graph equations by all ambient monomials of degree $a-1$ now gives a list $G_j(u)$ of degree $a$, affine-linear in $u$, generating the relative ideal sheaf. Their specializations generate the fibre ideals by right exactness. For a fixed nonzero degree-$a$ form $G$ vanishing on $\mathbf P^v$, append the redundant generators $G,u_1G,\ldots,u_mG$.

For sufficiently large $D$ choose constant degree-$D$ forms $A_j$ and set
\[
F(u)=\sum_j A_jG_j(u)=F_0+\sum_{i=1}^m u_i F_i,
\qquad e=a+D,\qquad H_u=V(F(u)).
\]
We require $F_0,\ldots,F_m$ linearly independent. This is a nonempty open condition, witnessed by using independent multipliers on the redundant generators alone. Impose simultaneously the three open conditions of Chapter~\ref{ch:ruling} for the central scheme $R_0$. These are smoothness of $H_0$, absence of lines outside $R_0$ and injectivity of
\[
H^0(L,\mathcal O_L(a))^{\oplus s}
 \xrightarrow{(A_j)}
H^0(L,\mathcal O_L(e))
\tag{M1}
\]
on every ruling line in $R_0$, where $s$ is the number of generators. To recall the estimates, singularity off $R_0$ imposes $N+1$ conditions by first jets, and singularity on $R_0$ imposes at least $N-v$ conditions by the linear normals. A line outside $R_0$ imposes at least $D+1$ independent conditions by multiplication by a generator nonzero on the line. A fixed nonzero relation tuple in (M1) also imposes at least $D+1$ conditions. In both latter cases the parameter spaces to exclude have dimension bounded independently of $D$. Since the polarization in the first two factors has even degree on every curve, every line inside $R_0$ is a ruling. All requirements hold on a common nonempty open of the irreducible multiplier space.

Shrink to an open $U$ about $0$ on which the hypersurface family $\mathcal H\to U$ is smooth. On the relative Fano scheme of lines, (M1) is a map of vector bundles given by pushforward on the universal line. Its failure of full column rank has closed image in $U$ by properness, missing the origin. After shrinking again the map is locally split injective everywhere. Consequently the relation $F=0$ on any family of lines forces each $G_j$ to vanish there, over arbitrary test schemes. Thus all families of lines lie in $R$.

Projection of such a line family to $W$ is constant on each geometric fibre by the even-degree argument. It descends to the test scheme. Locally one may take an affine neighbourhood of the image of a fibre and shrink the base by properness to map into this neighbourhood. The descent then follows from $p_*\mathcal O=\mathcal O$ for the projective line bundle $p$, and uniqueness gives gluing. Projection to the last $\mathbf P^1$ has degree one fibrewise and hence gives a relative isomorphism, by the invertibility of the corresponding maps of rank-two section bundles. This proves
\[
F_1(\mathcal H/U)=W_U
\tag{M2}
\]
as schemes over $U$. The Fano scheme is the Hilbert scheme of polynomial $t+1$. Indeed a geometric subscheme with this polynomial has a line as its one-dimensional reduction and no room for extra finite-length contributions. In families the linear equations are recovered by the rank-two quotient of ambient linear forms by cohomology and base change, giving the same relative line.

\section{Base change at the central fibre}

We spell out the ideal-sheaf assertion for a nonflat morphism. The graph of the affine coordinates in $\PP^m\times\AAf^m$ is the common zero scheme of $y_i-u_i y_0$. It avoids $y_0=0$ scheme-theoretically since all projective coordinates would then vanish. On its affine chart it is a copy of the base by substitution. Intersecting it with the compactification therefore recovers $W$ with all its equations. The multipliers of multidegree $(2,1,1)$ generate a line bundle, so locally one of them is a unit after trivialization. The same applies to the final ambient multipliers.

For a base change $T\to\AAf^m$, tensor the presentation
\[
 \OO(-a)^{\oplus s}\longrightarrow\OO\longrightarrow
 \OO_R\longrightarrow0
\]
on the ambient product. Its last two arrows remain right exact. The image of the first is exactly the ideal of $R_T$. We do not require the abstract tensor product of the ideal sheaf to inject into the new structure sheaf. This is the only specialization statement used for the generators. For the relations on the universal line, injectivity on the central fibre is instead strengthened to local split injectivity by nonvanishing of minors. Tensoring that injection with a nonflat parameter ring remains injective.

\section{Families of lines and their automorphisms}

For a map from a family of projective lines to $W$, the local descent just used follows by choosing an affine neighbourhood of the single image point on each geometric fibre. Properness excludes the inverse image of its complement after shrinking the base. On the affine neighbourhood all the coordinate functions come from the base, since the pushforward of the structure sheaf is the structure sheaf. The resulting equations hold over the base because that pullback on functions is injective. The other projection is an isomorphism of projective line bundles. To see this, the pullback of $\OO(1)$ has relative degree one, so its section bundle has rank two and formation commutes with base change. The two coordinate sections give a basis on every fibre. Their determinant is a unit locally, which supplies an inverse projective map. This verifies the functorial identification in (M2).

The line as a subscheme has no residual freedom of parametrization. An ideal sheaf regarded as a stable sheaf has scalar automorphisms. We next identify exactly where this scalar enters the relative moduli problem.

\chapter{Moving surfaces and nonflat moduli}\label{ch:move}

\section{From the relative line scheme to stable bundles}

Work over the neighbourhood $U$ of Chapter~\ref{ch:params}. On $\mathcal H\times_U W_U$ take the ideal of the universal line. It is flat over $W_U$ because the structure sheaves of the ambient family and of the universal line are flat over that base. On each ambient fibre $H_u$ the ideal $I$ has rank one, is torsion-free, and is slope-stable. Since a line has codimension at least three,
\[
 \Hom(I,\OO_{H_u})=\CC,\qquad \Ext^1(I,\OO_{H_u})=0 .
\]
Indeed $\Ext^i(\OO_{\ell},\OO_{H_u})$ vanishes for $i<3$ by duality, and $H^1(\OO_{H_u})=0$. These are fibre calculations. On a chart carrying a flat family of such ideals, Lemmas~\ref{lem:perfect} and \ref{lem:split} give the relative Hom line and its base change property. Evaluating against this line recovers an inclusion into a base line twist of the structure sheaf, with flat cokernel on a neighbourhood. Untwisting gives a family of subschemes with polynomial $z+1$.

It follows that the open substack in the relative stable stack is the stack of the recovered lines with a line bundle on the test scheme. On the stable moduli space this is the open $W_U$ itself, with the universal ideal as a chosen family. The relative semistable moduli scheme exists and is projective over $U$ by Simpson \cite[Theorem 1.21]{Simpson}. The image is closed because $W_U$ is proper over $U$ and the target is separated. Neither this argument nor the construction of the universal ideal imposes flatness of $W_U$ over $U$.

At each evaluation stage choose $m$ uniformly for the family over $W_0$ on the single smooth $H_0$. Theorem~\ref{th:kernel} gives slope stability of the kernels. Require \eqref{eq:three} as well. The locus of the cohomology and Ext vanishings is open by the perfect-complex calculation. On it the formation of sections commutes with base change. Global generation is then open by properness. Shrink $U$ so the entire family lies in these opens, using that the image in $U$ of the closed bad locus on $W_U$ is closed and misses $0$. Now the new kernel is flat, and the same argument using openness of slope stability applies to it. The polynomial is forced by the evaluation sequence and is constant across every fibre and every component.

Proposition~\ref{prop:inverse} gives the inverse on relative families. Scalar automorphisms act by the original scalar on the kernels. The neutral stable gerbe over $W_U$ is therefore transported with its section. One may see the resulting open immersion on schemes by trivializing the stable gerbe étale locally in the target. Properness again makes the open closed. After $n$ steps the family is a vector bundle by dimension shifting. We may impose rank at least two.

\section{Restricting the moving family}

On the central hypersurface choose $N-3$ general ambient equations of successively large degrees, all greater than $e$. Apply the construction of Chapter~\ref{ch:cut} to these additional cuts. Their intersection in ambient space is a \textbf{fixed smooth threefold} $Z$ with ample cotangent bundle. The cuts on $H_0$ give smooth successive intersections ending with $S_0$, chosen with Picard group generated by the hyperplane bundle. We may require the penultimate intersection on $H_0$ to miss $R_0$ since $3+\dim R_0<n$. After shrinking $U$, all successive intersections on $H_u$ are smooth and the penultimate intersections still miss $R_u$ by properness. The final surfaces are $S_u=Z\cap H_u$. They have ample cotangent by quotient, ample canonical bundle by adjunction and trivial fundamental group by Lefschetz.

We detail why the restriction comparison of Chapter~\ref{ch:rest} holds over this moving base. At a step from $X$ to a degree-$d$ divisor $T$, choose $d$ on the central fibre large enough to retain slope stability of all restrictions and give
\[
H^i(X,E^\vee\otimes E'(-d))=0,\qquad 0\le i\le 2
\]
for each pair of bundles in the family. These choices use the restriction theorem and uniform duality argument of Chapter~\ref{ch:rest}. They persist on all fibres after shrinking by openness and properness of $W_U$ and $W_U\times_U W_U$. The maps on Ext are isomorphisms in degrees zero and one and injective in degree two. The Hom isomorphism is universal in families. The derived pushforward of the negative twist has, locally, a perfect representative in degrees at least three by the fibre vanishings. Apply the restriction triangle after arbitrary base change. Hence restriction is a monomorphism on the indicated stacks.

For a small extension of local Artinian test schemes over $U$, the ambient family and divisor over the extension are specified in advance. A bundle on the smaller ambient family has an obstruction in $H^2(\operatorname{End} E)$ on the geometric fibre tensored with the extension ideal. Lift transition matrices on a trivializing affine cover. Their cocycle defect on triple intersections represents this obstruction, and restricting these same matrices to the moving divisor gives the obstruction there. A specified lift on the divisor makes the latter zero, hence the former zero by injectivity. Adjusting an ambient lift by a class in $H^1(\operatorname{End} E)$ gives the specified restricted lift by the degree-one isomorphism. This proves formal étaleness over $U$. Thus the finite-type monomorphism is an open immersion, by the infinitesimal criterion on charts. Properness on the scheme side again gives a closed image. This completes the relative comparison.

Because the added degrees are greater than $e$, restriction of degree-$e$ forms to $Z$ is injective by the complete intersection ideal. The independent $F_i$ give the promised linear system. Its affine tangent directions inject into $H^0(S_u,\mathcal O_{S_u}(e))$ since the kernel of restriction from $Z$ is spanned by the defining section of $S_u$. The boundary map to $H^1(S_u,T_{S_u})$ in the normal sequence is injective since $H^0(S_u,T_Z|_{S_u})=0$ by ampleness of $\Omega_Z^1$. Their composite is the Kodaira--Spencer map.

Finally each surface misses the original lines. Restricting the evaluation sequences there gives the recursion $[E_{i+1}]=v_i[\mathcal O]-[E_i(l_i)]$ starting from $[\mathcal O]$, with fixed integers $v_i,l_i$. This proves the $K$-class assertion including constancy of the determinant as a hyperplane power on each fibre. Increasing the last additional cutting degree $d$ makes the discriminant intersection linear in $d$ while $\chi(\mathcal O_{S_0})$ grows cubically with positive leading term. All preceding numerical data are fixed. Thus
\[
-\chi(\operatorname{End}_0 E)=
\int_{S_u}\big(2r c_2(E)-(r-1)c_1(E)^2\big)
 -(r^2-1)\chi(\mathcal O_{S_u})
\]
can be arbitrarily negative, with the same value on every fibre. This finishes the proof.

\section{Infinitesimal variation and the choice of the base}

The map just used is obtained from
\[
 0\to T_{S_u}\to T_Z|_{S_u}\to\OO_{S_u}(e)\to0.
\]
A nonzero map $\Omega_Z^1|_{S_u}\to\OO_{S_u}$ would restrict nontrivially on a suitable smooth curve. Its image on the curve would be a line quotient of an ample bundle and also a subsheaf of the structure sheaf, giving incompatible degrees. This proves the required vanishing. Differentiating the defining equation in the parameter directions gives the normal sections, up to a common sign. The kernel of restriction on $H^0(Z,\OO_Z(e))$ is the line spanned by that equation, since $H^0(Z,\OO_Z)=\CC$. A combination of $F_1,\ldots,F_m$ cannot be a nonzero multiple of $F_0+\sum u_i F_i$. Thus every tangent direction survives. This completes the proof of Theorem~\ref{th:relative}.

\begin{cor}\label{cor:base}
Let $W'\to T$ be projective over a finite-type complex scheme, and let $t\in T$ be a closed point with nonempty fibre. Locally at $t$, the same realization holds after pullback of a linear system from affine space.
\end{cor}
\begin{proof}
Choose an affine neighbourhood of $t$, embed it as a closed subscheme of an affine space, and translate $t$ to the origin. Composition with the closed immersion is projective. Apply Theorem~\ref{th:relative} and pull back to the embedded base. Its fibre product with the original source recovers the source since a closed immersion is a monomorphism. The open and closed stable identification holds on families modulo line twists, hence remains valid on an arbitrary base change, including a nonreduced one. This argument only needs the stable part of the relative moduli functor. Alternatively, in characteristic zero the invariant projection in the good quotient description is compatible with base change by the Reynolds operator.
\end{proof}

\begin{ex}[A nonflat existence locus]
Let $I\subset\CC[u_1,\ldots,u_m]$ be any ideal vanishing at the origin. Use $W=V(I)$ with its closed immersion. The indicated part of the moduli over an Artin test ring exists precisely when the chosen coordinates annihilate $I$. When it exists there is a unique section of that part of the stable scheme and a family up to line twist. In particular for $I=(u^k)$ it has a single reduced point on its central geometric fibre. Along $u\mapsto t$ into $\CC[t]/(t^a)$ this point lifts exactly for $a\le k$. All the geometric fibres for $u\ne0$ are empty in the selected part. The family of surfaces remains smooth.
\end{ex}

\section{Collisions and monodromy}

For any $q\ge2$ take the finite flat morphism
\[
\{(t,u):t^q+u_1t^{q-1}+\cdots+u_q=0\}\to\mathbb A^q.
\]
In a small coefficient ball the surfaces form a differentiably trivial smooth family by Ehresmann's theorem. Away from the discriminant the selected part of the moduli gives $q$ isolated reduced stable bundles. They have full symmetric monodromy even in an arbitrarily small ball. Indeed take $q$ distinct small real roots and interchange consecutive roots by half-turns in small discs avoiding all the other roots. Their elementary symmetric coordinates give loops in the discriminant complement staying arbitrarily close to zero after scaling all roots down. The resulting adjacent transpositions generate the symmetric group. At the origin the whole selected part becomes a single component $\operatorname{Spec}\mathbb C[t]/(t^q)$.

To read the first infinitesimal equation at the collision, lift $t=0$ and $u=0$ to dual numbers by $t=\epsilon c$ and $u_i=\epsilon v_i$. For $q\ge2$ the only first-order condition is $v_q=0$. The vertical tangent is one-dimensional, the total space of selected moduli is smooth since one can solve for $u_q$, and the central fibre has length $q$. These three facts distinguish the tangent of the total space, the tangent of a fibre and its scheme length. The symmetric monodromy concerns the isolated points away from the discriminant. The nonreduced structure is recorded by the relative algebraic moduli.

\chapter{One surface for sheaves of every length}\label{ch:points}

\section{Bounding just the simple factors}

We now prove the first part of Theorem~\ref{th:points}. A direct application of the finite-list theorem for $l=1,2,\ldots$ would give a sequence of surfaces. To keep the surface fixed we choose all the degrees on the stable factors alone.

Use $H$ and $\Phi$ from Chapter~\ref{ch:ruling}. For $w\in W$ the simple objects $k(w)$ go to $\OO_{L_w}$, stable sheaves of polynomial $z+1$. They form a bounded family over $W$. In every length the image of $\mathcal C_l(W)$ is saturated open and closed by Theorem~\ref{th:rul}, which allows extra components when $l>R$. Each object in the image is an iterated extension of these stable objects. Conversely every such extension lies in the image. Denote the category of these extensions, with zero included, by $\mathcal A$.

\begin{lem}\label{lem:unbounded}
Suppose a bounded family of stable sheaves with a common Hilbert polynomial generates an extension-closed category by finite successive extensions. On a smooth projective $n$-fold as in Theorem~\ref{th:internal}, choose a single twist for \eqref{eq:three} on the simple factors and for Gieseker stability of their kernels. Then all objects in the category satisfy \eqref{eq:three}, and the kernel operation on the category is exact, fully faithful and has extension-closed image. All transformed objects are semistable.
\end{lem}
\begin{proof}
Both families of vanishings pass through an extension by the long exact sequences. Generation does too, since sections of the quotient lift and generation is already known on the subobject. The snake lemma now proves exactness. Every transformed object is filtered by the stable transformed factors, with common polynomial. The inverse and extension diagrams of Chapter~\ref{ch:inverse} apply to each object. No constant in this proof grows with the length of the filtration.
\end{proof}

The common twist can be chosen by Theorem~\ref{th:kernel} or Proposition~\ref{prop:twostep} as required. The transformed generating family remains bounded by its construction over the same $W$. Repeat the lemma at least $n$ times. After the first step the factors have positive rank, so at the last step they are slope-stable. Their extensions are vector bundles as well. At every individual $l$ the inverse of Proposition~\ref{prop:inverse} is imposed with the open condition that the untwisted cokernel belong to the preceding open substack in length $l$. Thus openness holds for all $l$ with the very same choices. Extension closure gives saturation, and the original projective moduli scheme in length $l$ gives closedness by Proposition~\ref{prop:sat}.

At a restriction step choose the degree by the stable restriction bound for the family of simple factors and the cohomological bound on pairs of them. By the double filtration in Chapter~\ref{ch:rest} the latter works for every pair of iterated extensions. Consequently all the lifted sequences in the saturation proof are covered, including those whose length exceeds any fixed initial bound. The degree choices and surface properties of Chapter~\ref{ch:cut} now apply. We have obtained a single exact fully faithful $\Psi$ with polynomial $lQ$ in length $l$. The stable factors are simple in the semistable category. Every subobject or quotient there has a filtration by some of the same simples. This proves the Serre assertion.

\section{A fixed bundle representing sections}

There is a useful enhancement of the construction. Include the one extra sheaf $\Phi\OO_W$ at the outset. It may be impure. At each evaluation step impose the generation and vanishing conditions on its current transform, without requiring stability. The recovery of Hom by dual evaluation only requires these conditions. Include its final transform in the bounded family for the pairwise cohomology vanishings at every cut. No stable restriction assertion is needed for that bundle. Denote its restriction by $B$. Then for every finite-length sheaf $T$,
\begin{equation}\label{eq:homsource}
 \Hom_S(B,\Psi T)\simeq\Hom_W(\OO_W,T)=H^0(W,T).
\end{equation}
This holds on families, by the Hom calculations rather than a dimension count. It respects postcomposition and direct sums. In particular it detects the factorization of a map through any subobject in our semistable category.

For a base-flat family $T$ of finite length the support is finite over the base, since it is proper with finite fibres. The pushforward of $T$ is locally free of rank the length, with arbitrary base change. Thus the family version of \eqref{eq:homsource} is particularly concrete. A frame of this bundle supplies all the linear data required to specify sections.

\section{Exact sequences, flags and automorphisms}

Given a diagram of image families over a test scheme, lift the objects by the open identifications and the maps by relative full faithfulness. Equalities of maps are reflected, so commutative diagrams stay commutative even over nilpotent parameters. A sequence which is exact in the target and has flat terms stays exact on every geometric fibre. In the source the exact faithful functor reflects exactness on fibres, since it sends their homology objects to zero. The fibre criterion of Chapter~\ref{ch:inverse} proves exactness in families. Conversely evaluation, closed pushforward, flat pullback and restriction of short exact sequences of vector bundles all preserve the indicated sequences.

It follows that the stacks of flags with given lengths identify with the corresponding parts of the stacks of flags of bundles. Isomorphisms on all test schemes also identify the group schemes of automorphisms. In particular for a family of $l$ copies of one simple object the full $\GL_l$ remains present, even though the projective moduli scheme records a single S-equivalence class.

\begin{cor}[A local algebra from a single point]
For a closed point $w\in W$, the category of iterated self-extensions of the single bundle $\Psi k(w)$ in coherent sheaves on $S$ is equivalent to the category of finite-length modules over $\widehat{\OO}_{W,w}$. The Zariski tangent space at $w$ identifies with $\Ext^1_S(\Psi k(w),\Psi k(w))$.
\end{cor}
\begin{proof}
An extension of semistable sheaves of one reduced polynomial remains semistable. Therefore all iterated extensions in the statement are in the Serre image. Their preimages are exactly the sheaves supported at $w$ with finite length. Such modules are killed by a power of the maximal ideal, so completion does not change them. The degree-one Yoneda groups agree by extension closure and full faithfulness. Applying $\Hom(-,k(w))$ to the maximal ideal sequence identifies the first self-Ext group with the dual of $\mathfrak m_w/\mathfrak m_w^2$.
\end{proof}

For instance any finite-dimensional commutative local $\CC$-algebra with residue $\CC$ is recovered by taking its spectrum for $W$. The resulting description includes extensions of every length. The use of commutativity here is essential to this particular argument through the spectrum.

\chapter{All lengths in a moving family}\label{ch:relpoints}

\section{A relative strengthening}

The constructions for moving surfaces and for unbounded length can be combined. Here we start on the hypersurface with the structure sheaves of the lines. For the ideal construction see Theorem~\ref{th:relative}. In particular we make a new choice of twists. Write $\mathcal C_l(W_U/U)$ for the stack on $U$ of flat families of sheaves on $W_U$ with fibres of length $l$. Let $C_l(W_U/U)$ denote its good moduli scheme.

\begin{thm}\label{th:relpoints}
In the situation of Theorem~\ref{th:relative} one may choose a single family of surfaces $\mathcal S\to U$ with the stated geometric properties, and a polynomial $Q$, for which all $l\ge1$ admit saturated open and closed immersions
\begin{align*}
 \mathcal C_l(W_U/U)&\longrightarrow\MM_{\mathcal S/U}(lQ),\\
 C_l(W_U/U)&\longrightarrow M_{\mathcal S/U}(lQ).
\end{align*}
They are compatible with extension diagrams of arbitrary finite lengths. The target objects in the images are vector bundles whose stable factors are slope-stable. For $l=1$ we again obtain the realization of $W_U$, including the numerical assertions of Theorem~\ref{th:relative}.
\end{thm}

Here all the parameter schemes in an extension diagram map to $U$ by the same map. We do not make a relative assertion about the auxiliary source bundle $B$ of Chapter~\ref{ch:points}. In the nonflat case the additional object $\OO_W$ used in the absolute construction need not be a flat family.

\section{The source quotient over a nonflat base}

Embed $W_U$ in $\PP^p_U$ as in Chapter~\ref{ch:params}. Length-$l$ sheaves are automatically semistable. Their stack on the ambient projective space is the base change of the corresponding absolute stack, with projective good moduli scheme over $U$. Sheaves on $W_U$ give the closed substack cut out by annihilation by its ideal. Here is one way to check closedness as a scheme condition. On an affine part of the base choose finitely many homogeneous generators of the ideal sheaf. For a family $E$ of length $l$ on the projective space, multiplication by a degree-$a$ generator gives a map
\[
                f_* E\longrightarrow f_* E(a),
\]
where $f$ projects to the parameter scheme. Both bundles commute with all base change since the support is finite over that scheme. The pushforward is faithful on morphisms supported on this finite scheme. Thus vanishing of all the matrix entries represents the condition on any base change. Locally the ideal generators remain generators of the image ideal after base change by right exactness. These closed conditions glue and represent sheaves on the closed subscheme by full faithfulness of closed pushforward.

On a quotient chart the closed locus is invariant. The good quotient of the closed substack is a closed subscheme of the ambient good quotient. Indeed on affine invariant charts, surjectivity on invariants for a quotient algebra follows from linear reductivity in characteristic zero, or equivalently exactness in the good moduli space property \cite{Alper}. This gives the asserted projective $C_l(W_U/U)$ without needing flatness of $W_U\to U$. It also keeps the full scheme structure imposed by the annihilation equations. In length one the graph argument of Chapter~\ref{ch:cut} gives $C_1(W_U/U)=W_U$.

\section{The support test with moving equations}

Let $\mathcal R=W_U\times\PP^1$, with maps $p:\mathcal R\to W_U$ and $i:\mathcal R\hookrightarrow\mathcal H$. Use the constant multipliers and parameter-dependent generators $G_j(u)$ of Chapter~\ref{ch:params}. On the rulings, multiplication by the row $(A_j)$ defines a locally split injection after $p_*$ exactly as in Chapter~\ref{ch:ruling}. The rank condition holds on all the ruling lines after the one shrinking in Chapter~\ref{ch:params}. Thus the relation test for maps between sheaves of the form $i_*p^*E$ holds on each fibre, over any residue field extension. It also gives full faithfulness and extension closure on each fixed fibre.

To prove relative openness, take a small extension $A'\to A$ with kernel $J$ annihilated by the maximal ideal, and fix the map $\Spec A'\to U$. Let $T'$ be a flat family on the indicated moving hypersurface whose reduction $T$ is in the image. Let $T_0=i_{0*}p_0^*E_0$ be its special fibre, using $0$ here for the closed point of the test scheme. Flatness gives a sequence on the moving ambient space
\[
             0\to T_0\otimes J\to T'\to T\to0 .
\]
Each $G_j(u)$ kills $T$. Hence multiplication on $T'$ takes values in $T_0(a)\otimes J$. Since this target is killed by the maximal ideal, the map factors uniquely through $T_0$, giving
\[
            g_j:T_0\longrightarrow T_0(a)\otimes J.
\]
The equation of the moving hypersurface says $\sum A_jg_j=0$ with the multipliers restricted to the special fibre. The injection of Chapter~\ref{ch:ruling} for $E_0$ and $E_0\otimes J$ forces every $g_j$ to be zero. Therefore the actual moving generators annihilate $T'$. In particular $T'$ is a sheaf on $\mathcal R_{A'}$.

It remains to check descent from this product. Regard the two ends of the sequence as sheaves on $\mathcal R_{A'}$. Both are pulled back from $W_{A'}$, viewing sheaves over the smaller rings by closed pushforward. This follows from the Cartesian square for the projection of a projective line product, which is flat over its first factor. The left term has zero higher direct images under $p_{A'}$. Push forward the exact sequence and pull it back along the flat projection. The counit maps give a diagram with exact rows and isomorphisms at the ends. Thus
\[
                p_{A'}^*p_{A'*}T'\simeq T'.
\]
Flatness over $A'$ descends by faithful flatness and the identification on reduction is the specified one by adjunction. Lemma~\ref{lem:open} proves the open immersion. The crucial step uses the $G_j(u)$ evaluated in $A'$ itself. Merely imposing the equations at the closed parameter would not give this conclusion.

\section{One sequence of twists over one open}

\begin{proof}[Proof of Theorem~\ref{th:relpoints}]
The preceding open immersion sends a length-$l$ fibre to a sheaf of polynomial $l(z+1)$, with the same semistable factors as in Chapter~\ref{ch:simpson}. On geometric fibres its image is saturated by extension closure and the stability of the ruling sheaves. Proposition~\ref{prop:sat} and projectivity of $C_l(W_U/U)$ yield open and closed immersions for this first step.

The family of simple factors is the structure sheaf of the universal line over $W_U$. It is flat over $W_U$ regardless of flatness over $U$. Choose the first twist by the bounded family over $W_0$, applying Proposition~\ref{prop:twostep} for the first Gieseker comparison. Shrink $U$ using the argument of Chapter~\ref{ch:move} on just this family. At each later evaluation use the positive-rank comparison. The successive families on $W_U$ remain flat over that scheme with proper support, and the open conditions hold over a common neighbourhood after the finitely many steps. On any geometric fibre Lemma~\ref{lem:unbounded} propagates them through every finite extension of those factors. This suffices on arbitrary parameter schemes since the base change of the section bundles and of dual evaluation is proved on neighbourhoods by the two perfect-complex lemmas.

Use the restriction comparison on the family of factors and on pairs over $W_U\times_U W_U$. Once again the vanishings for pairs propagate through every extension on each geometric fibre. Formal étaleness for the moving cuts is exactly the calculation of Section~\ref{sec:cech}. The inverse, saturation and properness arguments now apply individually in each length without further shrinking. The same choices preserve maps and exact diagrams by Chapter~\ref{ch:points}.

For the numerical assertion in length one, the initial structure sheaf of the line has zero restriction in $K^0$ on the surface, since their supports are disjoint. Thus the recursion \eqref{eq:rec} starts at $(0,0,0)$ with initial polynomial $z+1$ on the hypersurface. From the first step on it is a positive-rank recursion and we can require final rank at least two. Increasing the last degree gives arbitrarily negative expected dimension as before. This proves the theorem.
\end{proof}

\begin{ex}[Two sources of nilpotents]
For $W=\Spec\CC[t,u]/(t^q-u)$ over the $u$-line, trivializing the vector bundle of sections of a family of length $l$ gives the matrix equation
\[
                      T^q=u I_l.
\]
The quotient by changes of frame is exactly the relative stack on this affine base. On the central fibre it includes all extensions with a nilpotent operator killed by the $q$th power. On the other hand replacing the base by $u^a=0$ imposes that equation on the parameter itself. The comparison preserves both sorts of equations on nonreduced test rings. For instance, in length one the resulting selected scheme over this base has coordinate ring $\CC[t]/(t^{qa})$.
\end{ex}

\chapter{Quot schemes from a fixed source bundle}\label{ch:pair}

\section{A parameter independent of length}

In this chapter $r$ denotes length, so the rank of the corresponding bundle is $r$ times the rank at a simple object. Take $B$ from \eqref{eq:homsource}. The point of working with a pair is that the chosen generators of a finite-length sheaf remain part of its moduli data. For the source $B^{\oplus q}$, no quotient by changes of basis of its $q$ summands is taken.

We use the stability convention and moduli spaces of Lin \cite{Lin} for nonzero maps from a fixed sheaf. Let $e$ be the multiplicity of $Q$, namely twice its leading coefficient, and choose $0<\delta<1/e$ rational and constant. For a pair $\alpha:B^{\oplus q}\to E$ in the image on the sheaf side, stability requires for each proper nonzero subsheaf $F\subset E$ that
\[
\frac{P_F+\epsilon_F\delta}{e_F}
 <
\frac{P_E+\delta}{re},
\]
where $e_F$ denotes multiplicity and $\epsilon_F=1$ if the image of $\alpha$ lies in $F$, zero otherwise. Since $E$ is semistable, the only issue is a subsheaf with equal reduced polynomial. Indeed for strict inequality before adding $\delta$, either the difference grows with the argument or it is a positive constant at least $1/(e e_F)$, by integrality of $P_F(0)$ and $Q(0)$ and the identity $P_E/(re)=Q/e$. Our choice of $\delta$ preserves strictness in both cases. If the reduced polynomials coincide, then $e_F<re$ and the pair condition holds strictly precisely when $\epsilon_F=0$.

Hence stability is equivalent to the requirement that no proper subobject in the semistable category contain the image of the nonzero map. Such subobjects are exactly the transforms of subobjects of $T$ for $E=\Psi T$. The Hom comparison with $B$ shows this is precisely surjectivity of the corresponding map $\mathcal O_W^q\to T$. These assertions apply fibrewise. A quotient is surjective on a family if it is so on the fibres. Consequently the functor of stable pairs with the indicated underlying bundles is identified with the length-$r$ Quot functor, including nonreduced test schemes.

For clarity about openness, forget the map on the stable-pair locus where the underlying sheaf is semistable, which is open. The required part is the inverse image of the open image in Chapter~\ref{ch:points}. Lin \cite[Theorem 1]{Lin} represents the stable-pair functor by an open in the projective semistable-pair moduli scheme. The identified open is also closed since the Quot scheme is projective. This proves the stable-pair assertion.

\section{Why a small constant works}

The possible walls for a fixed polynomial are discrete. What needs explanation here is why the same interval works as $r$ grows. Write
\[
 D_F(z)=\frac{Q(z)}{e}-\frac{P_F(z)}{e_F}.
\]
If this is a positive constant then
$e e_F D_F=e_F Q(0)-eP_F(0)$ is a positive integer independent of any cancellation involving the length. The largest adverse shift is at most $\delta/e_F$, strictly less than $1/(e e_F)$. If $D_F=0$, the proper quotient $E/F$ has nonzero polynomial proportional to $Q$, so $e_F<re$. The two shifts are then strictly ordered. There is no equality wall for the nonzero maps on this locus. We may take $\delta=1/(2e)$ once and for all.

For the factorization condition, write $F=\Psi T'$ with $T'\subset T$. The square
\[
\begin{array}{ccc}
 \Hom_W(\OO_W^q,T')&\longrightarrow&\Hom_W(\OO_W^q,T)\\
 \downarrow\wr&&\downarrow\wr\\
 \Hom_S(B^{\oplus q},F)&\longrightarrow&\Hom_S(B^{\oplus q},E)
\end{array}
\]
commutes by naturality. The upper arrow contains the chosen element in its image precisely when the lower one does. The actual image of $\OO_W^q\to T$ is a subobject in the finite-length category. Hence failure of surjectivity always supplies a destabilizing subobject upstairs. In the other direction a destabilizing $F$ comes from such a proper subobject, proving equivalence. The map from $B^{\oplus q}$ need not be surjective as a map of sheaves on $S$.

\section{A family calculation}

Let an affine base carry $T$ with support in an affine open $\Spec R\subset W$. Locally on that base the family is a free module $M$ over its parameter ring with an action of $R$. A choice of $q$ elements corresponds to a map from the free $R$-module after extension of scalars. They generate if the submodule spanned by their $R$-translates is $M$. Over a local Artin ring this is detected modulo the maximal ideal, but the choices of generators themselves can move infinitesimally. The Hom isomorphism transports the actual elements and all their relations. A compatible automorphism of a generated object is the identity. Flat descent glues the presentations, and the stable-pair functor therefore carries the same scheme structure as the Quot functor. This concludes Theorem~\ref{th:points}.

\begin{ex}
Take $W=\Spec\CC[t]/(t^a)$, $a\ge2$. In length $r$, a sheaf with a chosen frame over the parameter scheme is a matrix $T$ satisfying $T^a=0$ as a matrix identity. For $r=1$ the parameter equation is still $t^a=0$. For $q=1$ the pair condition is the existence of the specified cyclic vector. For $r=a$ a length-$a$ quotient of the regular module is an isomorphism, also on flat families by the fibrewise isomorphism criterion. Thus two parts of the same surface construction give the nonreduced scheme of length $a$ in the first example and a single reduced point for the latter Quot scheme.
\end{ex}

\chapter{Commuting matrices on a fixed surface}\label{ch:mat}

\section{Starting directly in projective space}

\begin{thm}\label{th:matrix}
Fix $d\ge3$. For every smooth successive complete intersection cut of $\PP^d$ down to a surface $S$, with successively sufficiently high degrees, there is a common $Q$ for which the stack of length-$r$ sheaves on $\PP^d$ occurs as a saturated open and closed substack of $\MM_S(rQ)$ for every $r\ge1$. The corresponding projective components are $\Sym^r(\PP^d)$. The pair assertion of Theorem~\ref{th:points} also holds with $W=\PP^d$. Inside the stack is an open
\[
       [C_d(r)/\GL_r],
\]
where $C_d(r)$ is the affine scheme of $d$ commuting $r$-by-$r$ matrices, cut out by the entries of the pairwise commutators.
\end{thm}
\begin{proof}
Start with $X=\PP^d$ and the identity functor on finite-length sheaves, and include the extra object $\OO_X$ for the pair comparison. There is no need for a ruling embedding here. For a simple $k(w)$ the first complete kernel is $I_w$, a slope-stable rank-one sheaf. Choose the first twist sufficiently large also for the extra object. Then use Lemma~\ref{lem:unbounded} and the positive-rank theorem. The restriction, Hom and pair arguments of Chapters~\ref{ch:points} and \ref{ch:pair} apply to every smooth successive cut in the stated degree range.

A sheaf supported in the affine chart $\mathbf A^d$ is a finite-dimensional module over a polynomial ring, hence a vector space with $d$ commuting endomorphisms. In families its pushforward to the parameter scheme is locally free of rank $r$, and choosing a basis gives precisely $C_d(r)$. Conversely the universal matrix tuple defines such a family with finite support over the base by Cayley--Hamilton. Thus the assertion on quotient stacks is scheme-theoretic.

On this chart the invariant-theory quotient is the symmetric power of the affine chart by Vaccarino's theorem \cite{Vacc} in characteristic zero. The support-in-chart condition is open and saturated, since the support is read off from the simple factors. These opens as the hyperplane at infinity varies cover the entire stack. The symmetric power identifications glue, since on closed points they take a semisimple representation to its unordered spectrum with multiplicity and the quotient charts are reduced. Equivalently the identifications are functorial under restriction of the affine chart. This proves the assertion about the projective moduli scheme.
\end{proof}

In the matrix description each of the $d$ coordinates satisfies a monic polynomial of degree $r$ on the free module, by Cayley--Hamilton over the parameter ring. This finite-support condition permits extension across the projective boundary, since the support is proper over the parameter and lies in the affine chart. The affine charts suffice even for sheaves having several distinct support points, by choosing a hyperplane avoiding their finite union. The scheme of commuting matrices can have nilpotents while its invariant ring is reduced.

For $d=3$ the surface may be any sufficiently high degree smooth surface in $\PP^3$. For $d\ge4$ the inequality $d-2\ge d/2$ lets us impose ampleness of the cotangent bundle for general choices by \cite{Xie}. In both cases we can impose Picard number one by a very general last cut. Simple connectivity holds for the smooth complete intersections by Lefschetz.

\section{Unbounded orders of generic nilpotence}

\begin{cor}
For $d\ge4$, on a single such surface the nilpotence indices at generic points of irreducible components of the stable-pair schemes for $q=4$ are unbounded as $r$ varies. The same holds in smooth charts of the semistable bundle stacks in Theorem~\ref{th:matrix}, although the corresponding projective moduli schemes are reduced.
\end{cor}
\begin{proof}
By Jelisiejew and \v Sivic \cite[Theorem B]{JS} the length-eight Quot scheme on $\mathbf A^d$ with four generators has a generically nonreduced irreducible component when $d\ge4$. Denote this scheme by $Z$. Take $k$ copies and the open in $Z^k$ where the $k$ supports are pairwise disjoint. This open meets the product of $k$ generically nonreduced components, by translating separate copies in affine space. On this open direct sum defines an étale map to the length-$8k$ Quot scheme with the \textbf{same four generators}, using the diagonal map from the source of the quotients. Surjectivity follows from disjoint supports. Étaleness follows by the infinitesimal criterion. Over an Artinian thickening, the decomposition of the finite support into the prescribed disjoint pieces lifts uniquely because the defining idempotents lift uniquely. Restricting the quotient to each piece gives the unique lifted tuple.

At the generic point of the product component the nilradical has nonzero $k$-th power. Indeed choose a nonzero generic nilpotent on each factor. After shrinking around its generic point it is a nilpotent section generating a submodule supported on the whole reduced component. Their exterior tensor product over $\mathbb C$ is nonzero at the generic point of the product. To check this, the tensor product of the inclusions of these cyclic modules is injective over a field, and the tensor product of the modules has support the product of their supports, as can be tested on fibres. The resulting product of $k$ nilpotents is thus nonzero. This property descends to the generic point of an irreducible component of the target via the étale map, since nilradicals extend under étale base change and the map is open. The same holds in the projective-space Quot scheme containing this affine-support locus as an open. The pair comparison transfers the result to stable pairs.

For the stack statement, the map from this Quot scheme to the stack of length-$8k$ sheaves forgetting the generators is smooth. On a scheme chart of the stack it is the open of generating tuples in the fourth power of the vector bundle of sections of the finite-support family. Thus the same generic nilpotence occurs on smooth charts of the stack by smooth base change, since nilradicals extend under smooth morphisms over $\mathbb C$. The schematic distinction between the stack and its invariant quotient matters here.
\end{proof}

In the direct-sum argument the generic point of a product component lies in the disjoint-support open because the individual components are invariant under translation. Indeed the closure of the orbit of a component under a connected irreducible algebraic group is irreducible and contains that component, so it equals the component. At the generic point of the product the $k$ nilpotent sections therefore give a nonzero product. For an étale or smooth chart the ideal generated by the old nilradical is nilpotent locally and the quotient is smooth over a reduced scheme, hence reduced. This proves the claimed behavior of the nilradical. In particular the argument controls powers of the nilradical, a stronger assertion than mere failure of generic reducedness.

\section{A final distinction about singularity types}

Jelisiejew \cite[Theorem 1.3]{JJ} proves Murphy's Law up to retraction for Hilbert schemes of points in affine $16$-space. This gives a fixed-surface application with $q=1$. An open of the Hilbert scheme of points on $\PP^{16}$ is the scheme for the affine chart. Theorem~\ref{th:matrix} places it in an open of a stable-pair scheme on one surface. A retraction of pointed neighbourhoods remains a retraction after base change to $\CC$ at points that lift, and the smooth comparisons used in the definition of singularity type also survive base change. We get the corresponding retractions for those types defined over the integers with the indicated complex realizations. A retraction alone gives no identification of completed local rings. In Theorem~\ref{th:main} the surface may change with the desired scheme, and the completed local rings there agree exactly.

\chapter{What the comparisons preserve}\label{ch:scope}

\section{Higher-order equations at one stable bundle}

Fix a point $w$ of a connected projective scheme $W$ and let $E$ be its bundle from Theorem~\ref{th:main}. The open immersion gives
\[
 \widehat{\OO}_{M_S(Q),[E]}=\widehat{\OO}_{W,w}
\]
up to the specified isomorphism. Over a local Artin test algebra, the universal family and triviality of base line bundles identify the isomorphism classes of lifts. Scalar automorphisms remain on the stack. The trace map splits and $H^1(\OO_S)=0$, so the tangent space is also $H^1(S,\End_0 E)$. Fixing the determinant as an isomorphism class introduces no additional infinitesimal parameter. Choosing a trivialization of the determinant would change the automorphism statement.

Consider for example the Artin scheme with coordinate ring
\[
                  \CC[x,y]/(x^2,xy,y^4).
\]
It has basis $1,x,y,y^2,y^3$ and tangent dimension two. Over $\CC[t]/(t^3)$ a lift with linear coefficients $a,b$ for $x,y$ requires $a^2=ab=0$, so precisely the $y$-direction survives over $\CC$. A nonzero such direction continues over $\CC[t]/(t^4)$ and fails over $\CC[t]/(t^5)$ because of $y^4$. Testing only individual complex tangent directions would lose the mixed equation $xy=0$. The identification on all test algebras retains it. At the same time the dimension of $H^2(\End_0 E)$ can be made arbitrarily large by the last-degree calculation. It is an obstruction space, and its dimension need not be the minimal number of equations.

\section{The roles of the hypotheses}

The following distinctions summarize where the proofs can be used.
\begin{itemize}
\item The stability argument uses characteristic zero for differentiation on the incidence fibres and for tensor products of semistable bundles on a curve. The second coefficient is needed in positive rank. In divisorial support the degree budget is bounded without twisting the leading cycle.
\item The inverse evaluation argument uses vanishing of $H^1(\OO_X)$ and three Ext groups. These hypotheses are imposed on the ambient variety before cutting. No inverse evaluation assertion on an arbitrary surface is needed.
\item On a surface we use only the injective obstruction comparison from the preceding threefold. There is no claim of a derived equivalence with $W$. In particular a virtual class on some other moduli problem cannot be transported by these classical open immersions alone.
\item The single surface in the all-length assertion works because all the simple factors are bounded together. For a general finite list we choose the surface after fixing the polynomials. No fixed surface or common bound on rank for all projective schemes is asserted.
\item In the relative theorem the linear system moves on a fixed threefold depending on the input morphism. The open in the base may shrink. The central Picard group condition uses a very general divisor and the Kodaira--Spencer assertion uses ampleness on the fixed threefold.
\end{itemize}

The three operations thus serve different purposes. The equation on the hypersurface controls the allowed extensions, the complete kernel turns them into relations among global sections without introducing a choice of subspace, and the final cuts preserve their classical deformation problems in dimension two. On a smooth curve the self-$\Ext^2$ of a vector bundle vanishes. Stable bundle moduli there are smooth, so dimension two is the smallest dimension of a smooth host on which the arbitrary nonreduced components of Theorem~\ref{th:main} can occur.

\clearpage
\phantomsection

\end{document}